\documentclass[11pt,reqno]{amsart}
\usepackage[margin=0.95in,top=0.85in,bottom=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{graphicx,float,booktabs,array,enumitem,tikz,xcolor}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds}
\usepackage[hidelinks]{hyperref}
\definecolor{accent}{RGB}{32,74,135}
\definecolor{softbg}{RGB}{246,248,252}
\definecolor{softborder}{RGB}{185,198,220}
\definecolor{teal}{RGB}{0,105,87}
\definecolor{rust}{RGB}{170,72,32}
\definecolor{plum}{RGB}{108,52,128}
\hypersetup{
  pdftitle={Direct-Sum Closure and Higher-Dimensional Lower Bounds for Modes of Equal-Weight Gaussian Mixtures},
  pdfauthor={David Tarkenton},
  pdfsubject={Gaussian mixture models, number of modes, certified local maxima}}
\author{David Tarkenton}
\date{}
\makeatletter
\let\orig@setauthors\@setauthors
\def\@setauthors{%
  \orig@setauthors
  \par\vspace{5pt}%
  \vspace{3pt}%
  {\centering\normalfont\footnotesize December 2026\par}%
}
\makeatother

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\eps}{\varepsilon}
\newcommand{\bchoose}[2]{\binom{#1}{#2}}
\newcommand{\Bd}{B_d}
\newcommand{\Cert}{\mathrm{HasCertifiedModes}}
\newcommand{\Modes}{\mathrm{HasAtLeastModes}}
\newcommand{\SC}{\mathrm{IsStronglyConcaveOnBall}}
\newcommand{\distSq}{\mathrm{distSq}}
\newcommand{\Lbin}{L_{\mathrm{bin}}}
\newcommand{\Lpp}{L_{\mathrm{pp}}}
\newcommand{\Lbest}{L_{\mathrm{best}}}

\title[Direct-Sum Closure and Higher-Dimensional Lower Bounds]{Direct-Sum Closure and Higher-Dimensional Lower Bounds for Modes of Equal-Weight Gaussian Mixtures}

\begin{document}

\begin{abstract}
A Gaussian mixture of $k$ components in $\R^d$ can have more strict local maxima than $k$, and no simple count is sharp. We isolate two operations preserving certified modes of equal-weight Gaussian mixtures: a direct sum giving a $(k_1+k_2)$-component mixture in $\R^{d_1+d_2}$ with $m_1m_2$ certified modes from partners with $m_1$ and $m_2$, and a lift adding one dimension at fixed component and mode count. Both rest on explicit second-derivative bounds along line segments. Three certified planar seeds with $3$, $7$ and $20$ modes then yield $7^r$ modes in dimensions $2r$ and $2r+1$ on $3r$ components, $20^r$ modes in dimension $2r$ on $5r$ components, and the finite records $(d,k,m)=(3,5,20)$, $(4,5,21)$, $(4,6,49)$, $(4,10,400)$. All twelve statements are formalized in Lean~4 and replayed through six kernels; all bounds are lower bounds in flat space.
\end{abstract}

\maketitle

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\clip (0.000,0.000) rectangle (5.550,5.550);
\draw[softborder,line width=0.5pt] plot coordinates {(2.903,2.568) (2.903,2.573) (2.902,2.578) (2.902,2.583) (2.901,2.588) (2.900,2.593) (2.899,2.598) (2.898,2.603) (2.896,2.608) (2.895,2.613) (2.893,2.618) (2.891,2.622) (2.889,2.627) (2.886,2.631) (2.884,2.636) (2.881,2.640) (2.878,2.644) (2.875,2.648) (2.872,2.652) (2.869,2.656) (2.865,2.660) (2.862,2.663) (2.858,2.666) (2.854,2.670) (2.850,2.673) (2.846,2.676) (2.842,2.678) (2.837,2.681) (2.833,2.683) (2.828,2.686) (2.824,2.688) (2.819,2.690) (2.814,2.691) (2.810,2.693) (2.805,2.694) (2.800,2.695) (2.795,2.696) (2.790,2.697) (2.785,2.697) (2.780,2.697) (2.775,2.698) (2.770,2.697) (2.765,2.697) (2.760,2.697) (2.755,2.696) (2.750,2.695) (2.745,2.694) (2.740,2.693) (2.736,2.691) (2.731,2.690) (2.726,2.688) (2.722,2.686) (2.717,2.683) (2.713,2.681) (2.708,2.678) (2.704,2.676) (2.700,2.673) (2.696,2.670) (2.692,2.666) (2.688,2.663) (2.685,2.660) (2.681,2.656) (2.678,2.652) (2.675,2.648) (2.672,2.644) (2.669,2.640) (2.666,2.636) (2.664,2.631) (2.661,2.627) (2.659,2.622) (2.657,2.618) (2.655,2.613) (2.654,2.608) (2.652,2.603) (2.651,2.598) (2.650,2.593) (2.649,2.588) (2.648,2.583) (2.648,2.578) (2.647,2.573) (2.647,2.568) (2.647,2.563) (2.648,2.558) (2.648,2.553) (2.649,2.548) (2.650,2.543) (2.651,2.538) (2.652,2.533) (2.654,2.528) (2.655,2.523) (2.657,2.518) (2.659,2.514) (2.661,2.509) (2.664,2.505) (2.666,2.500) (2.669,2.496) (2.672,2.492) (2.675,2.488) (2.678,2.484) (2.681,2.480) (2.685,2.476) (2.688,2.473) (2.692,2.469) (2.696,2.466) (2.700,2.463) (2.704,2.460) (2.708,2.457) (2.713,2.455) (2.717,2.452) (2.722,2.450) (2.726,2.448) (2.731,2.446) (2.736,2.445) (2.740,2.443) (2.745,2.442) (2.750,2.441) (2.755,2.440) (2.760,2.439) (2.765,2.439) (2.770,2.438) (2.775,2.438) (2.780,2.438) (2.785,2.439) (2.790,2.439) (2.795,2.440) (2.800,2.441) (2.805,2.442) (2.810,2.443) (2.814,2.445) (2.819,2.446) (2.824,2.448) (2.828,2.450) (2.833,2.452) (2.837,2.455) (2.842,2.457) (2.846,2.460) (2.850,2.463) (2.854,2.466) (2.858,2.469) (2.862,2.473) (2.865,2.476) (2.869,2.480) (2.872,2.484) (2.875,2.488) (2.878,2.492) (2.881,2.496) (2.884,2.500) (2.886,2.505) (2.889,2.509) (2.891,2.514) (2.893,2.518) (2.895,2.523) (2.896,2.528) (2.898,2.533) (2.899,2.538) (2.900,2.543) (2.901,2.548) (2.902,2.553) (2.902,2.558) (2.903,2.563)};
\draw[accent!70,line width=0.55pt] (2.903,0.000) -- (2.903,5.550);
\draw[accent!70,line width=0.55pt] (0.000,3.619) -- (5.550,1.789);
\draw[accent!70,line width=0.55pt] (0.779,0.000) -- (4.752,5.550);
\draw[accent!70,line width=0.55pt] (4.455,0.000) -- (0.482,5.550);
\draw[accent!70,line width=0.55pt] (0.000,1.516) -- (5.550,3.347);
\draw[accent,fill=white,line width=0.5pt] (2.903,2.568) circle (1.15pt);
\draw[accent,fill=white,line width=0.5pt] (2.814,2.691) circle (1.15pt);
\draw[accent,fill=white,line width=0.5pt] (2.672,2.644) circle (1.15pt);
\draw[accent,fill=white,line width=0.5pt] (2.672,2.492) circle (1.15pt);
\draw[accent,fill=white,line width=0.5pt] (2.814,2.445) circle (1.15pt);
\draw[rust,fill=rust!22,line width=0.6pt] (2.903,5.053) circle (2.1pt);
\fill[rust] (2.903,5.053) circle (0.85pt);
\draw[rust,fill=rust!22,line width=0.6pt] (0.486,3.459) circle (2.1pt);
\fill[rust] (0.486,3.459) circle (0.85pt);
\draw[rust,fill=rust!22,line width=0.6pt] (1.232,0.634) circle (2.1pt);
\fill[rust] (1.232,0.634) circle (0.85pt);
\draw[rust,fill=rust!22,line width=0.6pt] (4.111,0.481) circle (2.1pt);
\fill[rust] (4.111,0.481) circle (0.85pt);
\draw[rust,fill=rust!22,line width=0.6pt] (5.143,3.213) circle (2.1pt);
\fill[rust] (5.143,3.213) circle (0.85pt);
\draw[black!45,dashed,line width=0.5pt] (2.269,2.104) rectangle (3.281,3.032);
\fill[plum] (2.626,2.568) circle (1.1pt);
\fill[plum] (2.729,2.424) circle (1.1pt);
\fill[plum] (2.895,2.479) circle (1.1pt);
\fill[plum] (2.895,2.657) circle (1.1pt);
\fill[plum] (2.729,2.711) circle (1.1pt);
\fill[teal] (3.185,2.568) circle (1.1pt);
\fill[teal] (2.902,2.963) circle (1.1pt);
\fill[teal] (2.444,2.812) circle (1.1pt);
\fill[teal] (2.444,2.324) circle (1.1pt);
\fill[teal] (2.902,2.173) circle (1.1pt);
\fill[accent] (2.932,2.568) circle (1.1pt);
\fill[accent] (2.824,2.719) circle (1.1pt);
\fill[accent] (2.648,2.662) circle (1.1pt);
\fill[accent] (2.648,2.474) circle (1.1pt);
\fill[accent] (2.824,2.416) circle (1.1pt);
\node[font=\small,anchor=north west,inner sep=1pt,fill=white] at (0.05,5.48) {(a)};
\end{tikzpicture}\hspace{0.28cm}\begin{tikzpicture}[x=1cm,y=1cm]
\draw[black!70,line width=0.45pt] (1.080,0.30) -- (8.820,0.30);
\draw[black!25,line width=0.35pt] (1.672,0.880) -- (1.672,0.880);
\draw[black!55,fill=white,line width=0.55pt] (1.672,0.880) circle (1.7pt);
\draw[black!55,line width=1.0pt] (1.672,0.735) -- (1.672,1.025);
\fill[rust] (1.672,0.880) circle (2.2pt);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.020,0.880) {$(2,2)$};
\draw[black!25,line width=0.35pt] (2.513,1.640) -- (2.700,1.640);
\draw[black!55,fill=white,line width=0.55pt] (2.513,1.640) circle (1.7pt);
\draw[black!55,line width=1.0pt] (2.513,1.495) -- (2.513,1.785);
\fill[rust] (2.700,1.640) circle (2.2pt);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.020,1.640) {$(2,3)$};
\draw[black!25,line width=0.35pt] (3.625,2.400) -- (3.974,2.400);
\draw[black!55,fill=white,line width=0.55pt] (3.625,2.400) circle (1.7pt);
\draw[black!55,line width=1.0pt] (3.625,2.255) -- (3.625,2.545);
\fill[rust] (3.974,2.400) circle (2.2pt);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.020,2.400) {$(2,5)$};
\draw[black!25,line width=0.35pt] (3.625,3.160) -- (3.974,3.160);
\draw[black!55,fill=white,line width=0.55pt] (3.625,3.160) circle (1.7pt);
\draw[black!55,line width=1.0pt] (4.653,3.015) -- (4.653,3.305);
\fill[rust] (3.974,3.160) circle (2.2pt);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.020,3.160) {$(3,5)$};
\draw[black!25,line width=0.35pt] (3.625,3.920) -- (4.033,3.920);
\draw[black!55,fill=white,line width=0.55pt] (3.625,3.920) circle (1.7pt);
\draw[black!55,line width=1.0pt] (5.494,3.775) -- (5.494,4.065);
\fill[rust] (4.033,3.920) circle (2.2pt);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.020,3.920) {$(4,5)$};
\draw[black!25,line width=0.35pt] (4.292,4.680) -- (5.061,4.680);
\draw[black!55,fill=white,line width=0.55pt] (4.292,4.680) circle (1.7pt);
\draw[black!55,line width=1.0pt] (6.207,4.535) -- (6.207,4.825);
\fill[rust] (5.061,4.680) circle (2.2pt);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.020,4.680) {$(4,6)$};
\draw[black!25,line width=0.35pt] (6.883,5.440) -- (7.608,5.440);
\draw[black!55,fill=white,line width=0.55pt] (6.883,5.440) circle (1.7pt);
\draw[black!55,line width=1.0pt] (8.313,5.295) -- (8.313,5.585);
\fill[rust] (7.608,5.440) circle (2.2pt);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.020,5.440) {$(4,10)$};
\draw[black!70,line width=0.45pt] (1.672,0.30) -- (1.672,0.20);
\node[font=\scriptsize,anchor=north,inner sep=1.5pt] at (1.672,0.22) {$3$};
\draw[black!70,line width=0.45pt] (3.133,0.30) -- (3.133,0.20);
\node[font=\scriptsize,anchor=north,inner sep=1.5pt] at (3.133,0.22) {$10$};
\draw[black!70,line width=0.45pt] (4.466,0.30) -- (4.466,0.20);
\node[font=\scriptsize,anchor=north,inner sep=1.5pt] at (4.466,0.22) {$30$};
\draw[black!70,line width=0.45pt] (5.926,0.30) -- (5.926,0.20);
\node[font=\scriptsize,anchor=north,inner sep=1.5pt] at (5.926,0.22) {$100$};
\draw[black!70,line width=0.45pt] (7.259,0.30) -- (7.259,0.20);
\node[font=\scriptsize,anchor=north,inner sep=1.5pt] at (7.259,0.22) {$300$};
\draw[black!70,line width=0.45pt] (8.720,0.30) -- (8.720,0.20);
\node[font=\scriptsize,anchor=north,inner sep=1.5pt] at (8.720,0.22) {$1000$};
\node[font=\scriptsize,anchor=north,inner sep=1.5pt] at (4.95,-0.06) {certified mode count (log scale)};
\fill[rust] (1.360,6.000) circle (2.1pt);
\node[font=\scriptsize,anchor=west,inner sep=1.5pt] at (1.440,6.000) {this paper};
\draw[black!55,fill=white,line width=0.55pt] (3.660,6.000) circle (1.7pt);
\node[font=\scriptsize,anchor=west,inner sep=1.5pt] at (3.740,6.000) {Nguyen $L_{\mathrm{best}}$};
\draw[black!55,line width=1.0pt] (6.220,5.880) -- (6.220,6.120);
\node[font=\scriptsize,anchor=west,inner sep=1.5pt] at (6.300,6.000) {binomial $B_d(k)$};
\node[font=\small,anchor=south west,inner sep=1pt] at (0.30,6.14) {(b)};
\end{tikzpicture}
\caption{The pentagonal seed and the certified mode counts.
(a)~The $k=5$ seed of Theorem~\ref{thm:main}(e): the five ridges $\{n_j\cdot x=313/200\}$ are tangent to the circle of radius $313/200$; component $j$ has mean $\mu_j=(313/200)n_j+30t_j$ (rust ring with central dot) and precision $n_jn_j^{\top}+M^{-2}t_jt_j^{\top}$ with $M=5\cdot10^5$, sharp in the direction $n_j$ and flat in the direction $t_j$. The $20$ certified modes form $4$ orbits of size $5$: one near the five means and three inside the dashed square, plotted as filled dots in plum (radius $1.821\ldots$), blue ($1.923\ldots$) and teal ($5.018\ldots$), enlarged in Figure~\ref{fig:seeds}(d).
(b)~Certified counts of Theorem~\ref{thm:main}(c)--(e), (i)--(l) (filled dots) against $\Lbest$ (open circles) and $\Bd(k)$ (vertical bars), on a logarithmic horizontal axis; at $(2,2)$ all three values equal $3$ and the markers coincide. All counts are exact integers.}
\label{fig:hero}
\end{figure}

\section{Introduction}\label{sec:intro}

\subsection{Modes of Gaussian mixtures}

For integers $d,k\ge1$ let $m(d,k)$ be the maximal number of strict local maxima of a $k$-component Gaussian mixture density on $\R^d$, with arbitrary positive weights and positive definite covariance matrices. A mode is a strict local maximum; the number of critical points of each Gaussian mixture is finite~\cite{AR26,Oku26}, and for each fixed $(d,k)$ the Khovanskii-type upper bounds of~\cite{AEH,Kho91} depend only on $(d,k)$ (uniformly over all $k$-component mixtures on $\R^d$), so $m(d,k)$ is well defined and finite. The quantification of $m(d,k)$ is a classical problem. In one dimension $m(1,k)=k$~\cite{CPW03}, with $k=2$ due to Behboodian~\cite{Beh70}; the two-component multivariate theory is governed by the ridgeline variety of Ray and Lindsay~\cite{RL05}, and Ray and Ren proved $m(d,2)=d+1$~\cite{RR12}. Am\'endola, Engstr\"om and Haase~\cite{AEH} recorded the conjecture, attributed to Sturmfels at the 2011 AIM workshop~\cite{AIM11}, that
\begin{equation}\label{eq:sturmfels}
m(d,k)=\bchoose{k+d-1}{d},
\end{equation}
and proved the lower bound $m(d,k)\ge\binom{k}{d}+k$; they also gave the first explicit upper bound via Khovanskii's theory of fewnomials~\cite{Kho91}.

The past year has moved the problem on several fronts. Kabata, Matsumoto and Okuno~\cite{KMO26} constructed an explicit equally weighted, heteroscedastic three-component bivariate mixture with at least seven nondegenerate modes, disproving~\eqref{eq:sturmfels} at $(d,k)=(2,3)$. Tarkenton~\cite{DT26} gave, for every $m\ge1$, an equal-weight planar mixture with $3m$ components and $\binom{3m+1}{2}+\lfloor 3m^2/2\rfloor$ modes, together with a pentagonal construction with $20$ modes from $5$ components. Pang~\cite{Pang26} proved that $m(d,k)=\Theta_k(d^{k-1})$ for fixed $k$ and constructed, for all $d,k\ge1$, $k$-component mixtures in $\R^d$ with diagonal covariance matrices and at least $\binom{k+d-1}{d}$ nondegenerate modes; his Lemma~2.1 lifts a prefix family one dimension at a time. That bound holds for unrestricted positive weights, and it already exceeds all four of our finite records in dimensions $d\ge3$ (Table~\ref{tab:records}); our gain there is the explicit equal-weight certificate rather than the count. Nguyen~\cite{Ngu26} derived explicit upper bounds for critical points and modes, and the lower bounds
\begin{equation}\label{eq:nguyen}
\begin{aligned}
\Lbin(d,k)&=k+\max_{2\le r\le\min(d,k)}\binom{k}{r},\\
\Lpp(d,k)&=\max_{1\le s\le S}\Bigl(k-2^s+\bigl(\lfloor d/s\rfloor+1\bigr)^{s-\rho_s}\bigl(\lfloor d/s\rfloor+2\bigr)^{\rho_s}\Bigr),
\end{aligned}
\end{equation}
where $S=\min(d,\lfloor\log_2 k\rfloor)$ and $\rho_s=d\bmod s$. Set $\Lbest=\max\{\Lbin,\Lpp\}$; the two mechanisms behind $\Lbin$ and $\Lpp$ are dimension lifting and remote padding, complemented by a Cartesian-product operation~\cite[Prop.~4.3]{Ngu26} that turns constructions in $(d_1,k_1)$ and $(d_2,k_2)$ into one with $d_1+d_2$ dimensions and $k_1k_2$ components.

\subsection{Main results}\label{sec:mainresults}

This paper isolates two operations on \emph{certified} modes of equal-weight Gaussian mixtures, adds a uniform treatment of three planar seeds, and records the consequences. A mode is certified here when it comes with a ball on which the density is strongly concave and on which the point is the strict maximum (Definition~\ref{def:certified}). The two operations are:

\begin{itemize}[leftmargin=1.4em,itemsep=1.5pt]
\item \emph{Direct sum.} A certified mixture in $\R^{d_1}$ with $k_1$ components and $m_1$ modes and one in $\R^{d_2}$ with $k_2$ components and $m_2$ modes combine into a certified mixture in $\R^{d_1+d_2}$ with $k_1+k_2$ components and $m_1m_2$ modes. The component count is \emph{added}; this is what distinguishes the operation from the Cartesian product of~\cite[Prop.~4.3(b)]{Ngu26}, which multiplies the component count.
\item \emph{Lift.} Appending a standard Gaussian factor turns a certified mixture in $\R^{d}$ with $k$ components and $m$ modes into one in $\R^{d+1}$ with the same $k$ and $m$. At the level of counts this monotonicity is Nguyen's~\cite[Prop.~4.1]{Ngu26}; the point here is a mode-by-mode certificate with explicit radii and constants.
\end{itemize}

Both operations are proved by one-dimensional second-derivative estimates on line segments: no Hessian eigenvalues, implicit-function theorem, or topological index is used. Combined with the planar seeds $(d,k,m)=(2,2,3)$, $(2,3,7)$ and $(2,5,20)$, they give exponential one-parameter families in every dimension $d\ge2$ and four finite records in dimensions $3$ and $4$.

\subsection{Statements}\label{sec:statements}

For a $d$-tuple $x\in\R^d$, a positive definite precision matrix $P$, and a $k$-component equal-weight mixture $M$ with means $\mu_1,\dots,\mu_k$ and precisions $P_1,\dots,P_k$, the density is
\begin{equation}\label{eq:density}
f_M(x)=\frac{1}{k(2\pi)^{d/2}}\sum_{i=1}^{k}(\det P_i)^{1/2}\exp\Bigl(-\tfrac12 (x-\mu_i)^{\top}P_i(x-\mu_i)\Bigr).
\end{equation}
Thus component $i$ is $\mathcal N(\mu_i,P_i^{-1})$ with weight $1/k$. The exact formal definitions are collected in Section~\ref{sec:defs}.

\begin{theorem}[Formal statements]\label{thm:main}
With the definitions of Section~\ref{sec:defs}, the following twelve statements hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em,itemsep=1.8pt]
\item Suppose $d_1,d_2,k_1,k_2\ge1$ and $m_1,m_2\ge0$. If both $\Cert(d_1,k_1,m_1)$ and $\Cert(d_2,k_2,m_2)$ hold, then
\[
\Cert(d_1+d_2,\ k_1+k_2,\ m_1m_2)\quad\text{holds.}
\]
\item If $d,k\ge1$ and $m\ge0$ and $\Cert(d,k,m)$ holds, then $\Cert(d+1,k,m)$ holds.
\item $\Cert(2,2,3)$.
\item $\Cert(2,3,7)$.
\item $\Cert(2,5,20)$.
\item For every integer $r\ge1$ there is an equal-weight mixture $M$ in $\R^{2r}$ with $3r$ components such that $f_M$ has at least $7^r$ modes.
\item For every integer $r\ge1$ there is an equal-weight mixture $M$ in $\R^{2r+1}$ with $3r$ components such that $f_M$ has at least $7^r$ modes.
\item For every integer $r\ge1$ there is an equal-weight mixture $M$ in $\R^{2r}$ with $5r$ components such that $f_M$ has at least $20^r$ modes.
\item There is an equal-weight mixture $M$ in $\R^{3}$ with $5$ components such that $f_M$ has at least $20$ modes.
\item There is an equal-weight mixture $M$ in $\R^{4}$ with $5$ components such that $f_M$ has at least $21$ modes.
\item There is an equal-weight mixture $M$ in $\R^{4}$ with $6$ components such that $f_M$ has at least $49$ modes.
\item There is an equal-weight mixture $M$ in $\R^{4}$ with $10$ components such that $f_M$ has at least $400$ modes.
\end{enumerate}
\end{theorem}

The formal predicates $\Cert(d,k,m)$ and ``$f_M$ has at least $m$ modes'' are Definitions~\ref{def:certified} and~\ref{def:modes} below. When $m_1m_2=0$ part~(a) is immediate because the conditions of Definition~\ref{def:certified} are vacuous for $m=0$ (one may still take zero means and identity precisions); the formal proof separates this case. Theorem~\ref{thm:main} is the literal list of the twelve formal statements; its transcription in Lean's notation is reproduced in Appendix~\ref{app:lean}.

\begin{corollary}[Explicit lower bounds]\label{cor:lower}
Write $m(d,k)$ for the supremum of the number of modes of a $k$-component Gaussian mixture density on $\R^d$. Then, with equal weights throughout,
\[
m(2r,3r)\ge 7^r,\quad m(2r+1,3r)\ge 7^r,\quad m(2r,5r)\ge 20^r\qquad(r\ge1),
\]
and
\[
m(3,5)\ge 20,\qquad m(4,5)\ge 21,\qquad m(4,6)\ge 49,\qquad m(4,10)\ge 400.
\]
Moreover, for $r\ge1$ the bound $7^r$ at $(d,k)=(2r,3r)$ and the bound $20^r$ at $(2r,5r)$ exceed $\Lbest(d,k)$ of~\eqref{eq:nguyen} for $1\le r\le 16$ and $1\le r\le4$ respectively, and the four finite records exceed $\Lbest$ at their parameter pairs.
\end{corollary}

Corollary~\ref{cor:lower} is a prose consequence of Theorem~\ref{thm:main}: clauses~(f)--(l) already carry the mode lower bounds, and the passage from ``at least $m$ modes'' to $m(d,k)\ge m$ is the definition of the supremum. The numerical comparison with~\cite{Ngu26} uses the closed forms~\eqref{eq:nguyen} and is not part of the formal statements; Table~\ref{tab:records} records the values. In particular, in the plane the seeds beat the binomial value $\bchoose{k+1}{2}$ at $k=3$ and $k=5$, while in dimensions $3$ and $4$ our records exceed $\Lbest$ but remain below the binomial lower bound $\bchoose{k+d-1}{d}$ of~\cite{Pang26}, which is unconditional in every dimension.

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\caption{Lower bounds for the maximal number of modes $m(d,k)$. All bounds are unconditional; $\bchoose{k}{d}=0$ for $d>k$.}
\label{tab:literature}
\begin{tabular}{@{}llll@{}}
\toprule
Source & Dimension $d$ & Components $k$ & Lower bound on $m(d,k)$ \\
\midrule
Am\'endola--Engstr\"om--Haase~\cite{AEH} & $d\ge2$ & $k\ge2$ & $\bchoose{k}{d}+k$ \\
Kabata--Matsumoto--Okuno~\cite{KMO26} & $2$ & $3$ & $7=\bchoose{3+1}{2}+1$ \\
Tarkenton~\cite{DT26} & $2$ & $3m$ & $\bchoose{3m+1}{2}+\lfloor 3m^2/2\rfloor$ \\
Tarkenton~\cite{DT26} (pentagonal seed) & $2$ & $5$ & $20$ \\
Pang~\cite{Pang26} & $d\ge1$ & $k\ge1$ & $\bchoose{k+d-1}{d}$ \\
Nguyen~\cite{Ngu26} & $d\ge2$ & $k\ge2$ & $\Lbest(d,k)$, see~\eqref{eq:nguyen} \\
\midrule
Theorem~\ref{thm:main}(c)--(e) & $2$ & $2,3,5$ & $3,\,7,\,20$ \quad(equal weights) \\
Theorem~\ref{thm:main}(f)--(h) & $2r,\,2r+1,\,2r$ & $3r,\,3r,\,5r$ & $7^r,\,7^r,\,20^r$ \quad(equal weights) \\
Theorem~\ref{thm:main}(i)--(l) & $3,4$ & $5;\,5,6,10$ & $20;\,21,49,400$ \quad(equal weights) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Scope and conventions}\label{sec:scope}

We state explicitly what is and is not proved.

\begin{enumerate}[label=({\alph*}),leftmargin=2.1em,itemsep=2pt]
\item \textbf{Lower bounds only.} Theorem~\ref{thm:main} asserts the existence of particular equal-weight mixtures with many modes. Nothing here bounds $m(d,k)$ from above; for $d\ge3$ the gap to the upper bounds of~\cite{AEH,Ngu26} is vast.

\item \textbf{Flat space, no topological index.} The ambient space is $\R^d$ with its standard Euclidean structure throughout. Every mode is certified by second-derivative estimates on an explicit ball; no topological index, Morse theory, curvature, or Euler characteristic is used. Nothing is claimed for curved spaces or non-Gaussian densities.

\item \textbf{Equal weights, heteroscedastic components.} All weights are $1/k$ and every component has its own precision matrix. The $k=3$ and $k=5$ seeds are regular-polygon configurations ($C_3$- and $C_5$-symmetric); the $k=2$ seed has two orthogonal ridge directions and a swap symmetry.

\item \textbf{Unconditional and quantitative.} There are no unproved hypotheses, no generic-position assumption, and no numerically assumed inequalities. Every constant in the certificates is an explicit rational number (or a rational expression in $\sqrt3$ or $\sqrt5$ in the anchors); every transcendental comparison is reduced to a rational Taylor enclosure in the formal proof (Section~\ref{sec:seeds}).

\item \textbf{Pre-existing conjecture versus structural statements.} Conjecture~\eqref{eq:sturmfels} is the published conjecture recorded in~\cite{AEH}, not a question posed here. The closure statements (a) and (b) and the ``certified modes'' formulation are structural statements proved in this paper; parts (c)--(l) are consequences for explicit parameter values.

\item \textbf{Non-generic constructions.} The seeds are highly non-generic: exact rotational symmetry, exact tangencies, and coincident ridge residuals. No genericity is assumed or needed.

\item \textbf{Formal boundary.} All twelve clauses of Theorem~\ref{thm:main} are formalized in Lean~4 (Section~\ref{sec:formal}). The tables of bounds, the comparison with~\cite{Ngu26}, the figures, and the numerical remarks such as the thresholds $r\le16$ and $r\le4$ in Corollary~\ref{cor:lower} are computed from exact rational arithmetic but are not themselves formal statements.
\end{enumerate}
\section{Certificates and one-dimensional calculus}\label{sec:defs}

\subsection{Definitions}

Let $d\ge1$. For $x,y\in\R^d$ write
\[
\distSq(x,y)=\sum_{i=1}^{d}(x_i-y_i)^2,\qquad |x|^2=\distSq(x,0),
\]
and for a real $d\times d$ matrix $P$ and $v\in\R^d$ write $\mathrm{quadForm}\,P\,v=v^{\top}Pv=\sum_{i,j=1}^d v_iP_{ij}v_j$. The closed Euclidean ball of centre $x_0$ and radius $r$ is
\[
\overline B(x_0,r)=\{x\in\R^d:\distSq(x,x_0)\le r^2\}.
\]
In the formal development $\R^d$ is the function type $\mathrm{Fin}\ d\to\R$ with the product topology; all sums are over $\mathrm{Fin}\ d$.

\begin{definition}[Equal-weight Gaussian mixtures]\label{def:gmm}
A positive definite precision matrix of size $d$ is a real matrix $P$ which is symmetric, satisfies $v^{\top}Pv>0$ for every $v\ne0$, and has $\det P>0$. An equal-weight Gaussian mixture of dimension $d$ with $k$ components is a pair $M=(\mu,P)$ consisting of $\mu:\{1,\dots,k\}\to\R^d$ and positive definite precision matrices $P_1,\dots,P_k$. Its density is $f_M$ given by~\eqref{eq:density}.
\end{definition}

The determinant condition $\det P>0$ is implied by positive definiteness; it is kept as part of the formal structure because the density formula uses $(\det P)^{1/2}$ and the formal proofs of the lifting closure use it to bound $(\det P)^{1/2}$. Component $i$ of $M$ is the Gaussian $\mathcal N(\mu_i,P_i^{-1})$ with weight $1/k$.

\begin{definition}[Modes]\label{def:modes}
Let $f:\R^d\to\R$ and $x\in\R^d$. The point $x$ is a \emph{strict local maximum} of $f$, written $\mathrm{IsStrictLocalMax}\,f\,x$, if there is $r>0$ such that $f(y)<f(x)$ whenever $y\ne x$ and $\distSq(y,x)<r^2$. The function $f$ has \emph{at least $m$ modes}, written $\Modes(f,m)$, if there exists an injective map $p:\{1,\dots,m\}\to\R^d$ such that every $p_j$ is a strict local maximum of $f$.
\end{definition}

\begin{definition}[Strong concavity on a ball]\label{def:sc}
For $f:\R^d\to\R$, $x_0\in\R^d$ and $r,c\in\R$, the predicate $\SC(f,x_0,r,c)$ holds if $c>0$ and
\begin{equation}\label{eq:sc}
(1-t)f(x)+tf(y)+\frac{c}{2}\,t(1-t)\,\distSq(x,y)\ \le\ f\bigl((1-t)x+ty\bigr)
\end{equation}
for all $x,y\in\overline B(x_0,r)$ and all $t\in[0,1]$.
\end{definition}

Thus $c$ is a lower bound for the strong-concavity modulus of $f$ on the ball $\overline B(x_0,r)$, measured with the squared Euclidean distance. No regularity of $f$ is assumed in~Definition~\ref{def:sc}; differentiability enters only through the sufficient criteria of Section~\ref{sec:segcalc}.

\begin{definition}[Certified modes]\label{def:certified}
For $d,k,m\in\N$ the predicate $\Cert(d,k,m)$ holds if there exist a $k$-component equal-weight mixture $M$ in $\R^d$, a map $p:\{1,\dots,m\}\to\R^d$, and functions $r,c:\{1,\dots,m\}\to\R$ such that
\begin{enumerate}[label=(\roman*),leftmargin=2.3em,itemsep=1pt]
\item $r_j>0$ for every $j$;
\item $(r_{j_1}+r_{j_2})^2<\distSq(p_{j_1},p_{j_2})$ whenever $j_1\ne j_2$;
\item $\SC(f_M,p_j,r_j,c_j)$ for every $j$;
\item $f_M(y)<f_M(p_j)$ for every $j$ and every $y\ne p_j$ with $\distSq(y,p_j)\le r_j^2$.
\end{enumerate}
The points $p_j$ are then called certified modes, $r_j$ their certified radii, and $c_j$ their certified curvature constants. Injectivity of $p$ is not assumed: it follows from~(ii), since $p_{j_1}=p_{j_2}$ with $j_1\ne j_2$ would give $(r_{j_1}+r_{j_2})^2<\distSq(p_{j_1},p_{j_2})=0$, contradicting $r_{j_1}+r_{j_2}>0$.
\end{definition}

Condition~(ii) says that the closed balls $\overline B(p_j,r_j)$ are pairwise disjoint; condition~(iii) says that each carries a uniform quadratic concave lower bound; condition~(iv) says that $p_j$ is the strict maximum on its own ball. We write $\Modes(f_M,m)$ for the conclusion of Definition~\ref{def:modes}.

\subsection{Certified modes are modes}

\begin{proposition}\label{prop:cert-to-modes}
If $\Cert(d,k,m)$ holds, then there is a $k$-component equal-weight mixture $M$ in $\R^d$ with $\Modes(f_M,m)$.
\end{proposition}

\begin{proof}
Let $M,p,r,c$ be as in Definition~\ref{def:certified}. The map $p$ is injective by condition~(ii), as just noted. Fix $j$. If $y\ne p_j$ and $\distSq(y,p_j)<r_j^2$, then $\distSq(y,p_j)\le r_j^2$, so $f_M(y)<f_M(p_j)$ by~(iv). Hence $\mathrm{IsStrictLocalMax}\,f_M\,p_j$ with radius $r_j$, and $\Modes(f_M,m)$ holds.
\end{proof}

Section~\ref{sec:formal} uses exactly Definitions~\ref{def:modes} and~\ref{def:certified}: $\Modes(f,m)$ asks for an injective $p$, while in $\Cert(d,k,m)$ injectivity follows from~(ii) rather than being assumed, and $\Cert$ is stated for all $d,k,m\in\N$.

\subsection{Segment calculus on a ball}\label{sec:segcalc}

The following five elementary lemmas are the analytic core of the paper. The first is the parallelogram identity, the second is compactness, and the last three translate between the convexity inequality~\eqref{eq:sc} and second derivatives along line segments.

\begin{lemma}[Parallelogram identity]\label{lem:parallelogram}
For all $x_0,x,y\in\R^d$ and $t\in\R$,
\begin{equation}\label{eq:parallelogram}
\distSq\bigl((1-t)x+ty,\,x_0\bigr)=(1-t)\distSq(x,x_0)+t\distSq(y,x_0)-t(1-t)\distSq(x,y).
\end{equation}
In particular $\overline B(x_0,r)$ is convex, and for $q,y\in\overline B(x_0,r)$ the midpoint $m=(q+y)/2$ satisfies $\distSq(m,x_0)\le r^2$ and $\distSq(m,q)=\frac14\distSq(y,q)$.
\end{lemma}

\begin{proof}
Expand coordinatewise: for real $a,b,c$ and $t\in\R$,
$(a+t(b-a)-c)^2=(1-t)(a-c)^2+t(b-c)^2-t(1-t)(a-b)^2$, as both sides are quadratic in $t$ with equal values at $t=0,1$ and equal derivative at $t=0$. Summing over $i$ gives~\eqref{eq:parallelogram}. If $x,y\in\overline B(x_0,r)$ and $t\in[0,1]$, then the right side of~\eqref{eq:parallelogram} is $\le(1-t)r^2+tr^2=r^2$. For $t=1/2$ and $x=q,y$ replaced by $y$, one gets $\distSq(m,x_0)=\frac12\distSq(q,x_0)+\frac12\distSq(y,x_0)-\frac14\distSq(q,y)\le r^2$ and $\distSq(m,q)=\frac14\distSq(y,q)$.
\end{proof}

\begin{lemma}[Closed balls are compact]\label{lem:compact}
For every $x_0\in\R^d$ and $r\ge0$ the set $\overline B(x_0,r)$ is compact.
\end{lemma}

\begin{proof}
It is closed as the preimage of $(-\infty,r^2]$ under the continuous map $x\mapsto\distSq(x,x_0)$. Every $x\in\overline B(x_0,r)$ satisfies $|x_i-x_{0,i}|\le r$ for each $i$, so $\overline B(x_0,r)$ is contained in the closed ball of radius $r$ for the sup-norm on $\R^d$. The space $(\R^d,\|\cdot\|_\infty)$ is proper, so that sup-norm ball is compact, and a closed subset of a compact set is compact.
\end{proof}

\begin{lemma}[Second-derivative test]\label{lem:seg-test}
Let $f:\R^d\to\R$, $x_0\in\R^d$ and $r,c\in\R$ with $c>0$. Suppose that for all $a,b\in\overline B(x_0,r)$ the function $u(t)=f(a+t(b-a))$ is continuous on $[0,1]$, differentiable on $(0,1)$, its derivative is differentiable on $(0,1)$, and
\begin{equation}\label{eq:segtest}
u''(t)\le -c\,\distSq(a,b)\qquad\text{for all }t\in(0,1).
\end{equation}
Then $\SC(f,x_0,r,c)$.
\end{lemma}

\begin{proof}
Put $K=\frac{c}{2}\distSq(a,b)$ and $\psi(t)=u(t)+Kt^2$. Then $\psi$ is continuous on $[0,1]$, differentiable on $(0,1)$, $\psi'$ is differentiable on $(0,1)$ with $\psi''=u''+c\,\distSq(a,b)\le0$. A differentiable function on an interval whose derivative is nonincreasing is concave: for $0<s<t<1$, the mean value theorem on $[0,s]$ and $[t,1]$ gives $\xi_1\in(0,s)$, $\xi_2\in(t,1)$ with $(\psi(s)-\psi(0))/s=\psi'(\xi_1)\ge\psi'(\xi_2)=(\psi(1)-\psi(t))/(1-t)$ because $\xi_1<\xi_2$; rearranging yields $(1-t)\psi(s)\ge(1-t)\psi(0)+s(\psi(1)-\psi(t))$, and taking $s=t$ gives $(1-t)\psi(0)+t\psi(1)\le\psi(t)$ for all $t\in(0,1)$; at $t=0,1$ the inequality is an equality. Now $\psi(0)=f(a)$, $\psi(1)=f(b)+K$, so
\[
(1-t)f(a)+tf(b)+Kt(1-t)\le u(t)=f\bigl((1-t)a+tb\bigr),
\]
which is~\eqref{eq:sc} because $Kt(1-t)=\frac{c}{2}t(1-t)\distSq(a,b)$.
\end{proof}

\begin{lemma}[Converse]\label{lem:seg-converse}
Let $\SC(f,x_0,r,c)$ hold, let $a,b\in\overline B(x_0,r)$, and suppose that $u(t)=f(a+t(b-a))$ is twice continuously differentiable on $\R$. Then
\[
u''(t)\le -c\,\distSq(a,b)\qquad\text{for all }t\in(0,1).
\]
\end{lemma}

\begin{proof}
Write $X(s)=a+s(b-a)$ and $\psi(s)=u(s)+\frac{c}{2}\distSq(a,b)s^2$. For $s_1,s_2\in(0,1)$ and $\theta\in[0,1]$, apply $\SC$ to $x=X(s_1)$, $y=X(s_2)$ and weight $\theta$ (with $\theta$ in place of $t$ in~\eqref{eq:sc}). Since $(1-\theta)X(s_1)+\theta X(s_2)=X((1-\theta)s_1+\theta s_2)$ and
\[
\distSq(X(s_1),X(s_2))=(s_2-s_1)^2\distSq(a,b),\qquad
(1-\theta)s_1^2+\theta s_2^2-\bigl((1-\theta)s_1+\theta s_2\bigr)^2=\theta(1-\theta)(s_2-s_1)^2,
\]
the inequality~\eqref{eq:sc} rearranges to $\psi((1-\theta)s_1+\theta s_2)\ge(1-\theta)\psi(s_1)+\theta\psi(s_2)$. Hence $\psi$ is concave on each compact subinterval of $(0,1)$. A twice differentiable concave function has nonincreasing derivative, so $\psi''(t)\le0$ on $(0,1)$. Since $\psi''=u''+c\,\distSq(a,b)$, this gives the claim.
\end{proof}

\begin{lemma}[Quadratic drop at the maximum]\label{lem:drop}
Let $\SC(f,x_0,r,c)$ hold, let $q\in\overline B(x_0,r)$ satisfy $f(y)\le f(q)$ for all $y\in\overline B(x_0,r)$. Then
\[
f(q)-f(y)\ \ge\ \frac{c}{4}\,\distSq(q,y)\qquad\text{for all }y\in\overline B(x_0,r).
\]
\end{lemma}

\begin{proof}
Let $m=\frac12 q+\frac12 y$. By Lemma~\ref{lem:parallelogram}, $m\in\overline B(x_0,r)$. Apply~\eqref{eq:sc} with $x=q$, $y=y$, $t=\frac12$ and use $f(m)\le f(q)$: $\frac12 f(q)+\frac12 f(y)+\frac{c}{8}\distSq(q,y)\le f(m)\le f(q)$, hence $f(q)-f(y)\ge\frac{c}{4}\distSq(q,y)$.
\end{proof}

\section{Direct-sum closure}\label{sec:directsum}

In this section we prove Theorem~\ref{thm:main}(a). Let $M_1$ be an equal-weight mixture in $\R^{d_1}$ with $k_1$ components and density $f_1$, and $M_2$ one in $\R^{d_2}$ with $k_2$ components and density $f_2$. For $\eps_1,\eps_2>0$ and $x=(x_1,x_2)\in\R^{d_1}\times\R^{d_2}$ put
\begin{equation}\label{eq:phi}
\phi(x)=\exp\Bigl(-\frac{\eps_1}{2}|x_2|^2\Bigr)f_1(x_1)+\exp\Bigl(-\frac{\eps_2}{2}|x_1|^2\Bigr)f_2(x_2).
\end{equation}
The block-diagonal mixture below has density $\alpha\phi$ for suitable positive $\alpha,\eps_1,\eps_2$.

\subsection{The block mixture and its density}

\begin{proposition}[Block mixture]\label{prop:block}
For all $\eps_1,\eps_2>0$ there is an equal-weight Gaussian mixture $M$ in $\R^{d_1+d_2}$ with $k_1+k_2$ components such that
\begin{equation}\label{eq:block-density}
f_M(x_1,x_2)=\kappa_1\exp\Bigl(-\frac{\eps_1}{2}|x_2|^2\Bigr)f_1(x_1)+\kappa_2\exp\Bigl(-\frac{\eps_2}{2}|x_1|^2\Bigr)f_2(x_2),
\end{equation}
where
\[
\kappa_1=\frac{k_1}{k_1+k_2}\Bigl(\frac{\eps_1}{2\pi}\Bigr)^{d_2/2},\qquad
\kappa_2=\frac{k_2}{k_1+k_2}\Bigl(\frac{\eps_2}{2\pi}\Bigr)^{d_1/2}.
\]
Given any $\alpha>0$, the choices
\begin{equation}\label{eq:eps-choice}
\eps_1=2\pi\Bigl(\frac{(k_1+k_2)\alpha}{k_1}\Bigr)^{2/d_2},\qquad
\eps_2=2\pi\Bigl(\frac{(k_1+k_2)\alpha}{k_2}\Bigr)^{2/d_1}
\end{equation}
give $\kappa_1=\kappa_2=\alpha$. As $\alpha\downarrow0$ both $\eps_1,\eps_2\downarrow0$.
\end{proposition}

\begin{proof}
Let $M_1$ have means $\mu^{(1)}_i$ and precision matrices $P^{(1)}_i$ ($i=1,\dots,k_1$), and $M_2$ means $\mu^{(2)}_j$ and precisions $P^{(2)}_j$ ($j=1,\dots,k_2$). Define $M$ to have $k_1+k_2$ components: for $i\le k_1$, mean $(\mu^{(1)}_i,0)$ and precision $\mathrm{diag}(P^{(1)}_i,\eps_1 I_{d_2})$; for $j\le k_2$, mean $(0,\mu^{(2)}_j)$ and precision $\mathrm{diag}(\eps_2 I_{d_1},P^{(2)}_j)$. The block matrices are symmetric; for $v=(v_1,v_2)$,
\[
v^{\top}\mathrm{diag}(P,\eps I)v=v_1^{\top}Pv_1+\eps|v_2|^2
\]
and $\det\mathrm{diag}(P,\eps I_{d_2})=\det(P)\eps^{d_2}$, so each block matrix is a positive definite precision matrix in the sense of Definition~\ref{def:gmm}. The quadratic forms at $x=(x_1,x_2)$ are $Q^{(1)}_i(x_1)+\eps_1|x_2|^2$ and $Q^{(2)}_j(x_2)+\eps_2|x_1|^2$, where $Q^{(1)}_i(x_1)=(x_1-\mu^{(1)}_i)^{\top}P^{(1)}_i(x_1-\mu^{(1)}_i)$ and similarly for $Q^{(2)}_j$. By~\eqref{eq:density},
\begin{multline*}
f_M(x_1,x_2)=\frac{1}{(k_1+k_2)(2\pi)^{(d_1+d_2)/2}}\Bigl[
\eps_1^{d_2/2}e^{-\eps_1|x_2|^2/2}\sum_{i=1}^{k_1}(\det P^{(1)}_i)^{1/2}e^{-Q^{(1)}_i(x_1)/2} \\
+\eps_2^{d_1/2}e^{-\eps_2|x_1|^2/2}\sum_{j=1}^{k_2}(\det P^{(2)}_j)^{1/2}e^{-Q^{(2)}_j(x_2)/2}\Bigr].
\end{multline*}
By~\eqref{eq:density}, the first sum equals $k_1(2\pi)^{d_1/2}f_1(x_1)$ and the second equals $k_2(2\pi)^{d_2/2}f_2(x_2)$. Factoring $(2\pi)^{(d_1+d_2)/2}=(2\pi)^{d_1/2}(2\pi)^{d_2/2}$ gives~\eqref{eq:block-density} with $\kappa_1,\kappa_2$ as stated. Substituting~\eqref{eq:eps-choice}, we have $\eps_1/(2\pi)=((k_1+k_2)\alpha/k_1)^{2/d_2}$, hence $(\eps_1/(2\pi))^{d_2/2}=(k_1+k_2)\alpha/k_1$ and $\kappa_1=\frac{k_1}{k_1+k_2}\cdot\frac{(k_1+k_2)\alpha}{k_1}=\alpha$. The computation for $\kappa_2$ is identical.
\end{proof}

\subsection{Second derivatives on product balls}

For an equal-weight mixture $M$ in $\R^d$ with $k$ components we use three explicit quantities. First, the uniform bound
\[
M_0(M)=\frac{1}{k(2\pi)^{d/2}}\sum_{l=1}^{k}(\det P_l)^{1/2},
\]
so that $0<f_M(x)\le M_0(M)$ for all $x$ because every exponential factor in~\eqref{eq:density} is $\le1$. Second, for $p\in\R^d$ and $r\ge0$ set
\[
R(p,r)=\bigl(2|p|^2+2r^2\bigr)^{1/2},
\]
so that $|x|\le R(p,r)$ for all $x\in\overline B(p,r)$ (by $\distSq(x,0)\le 2\distSq(x,p)+2\distSq(p,0)$). Third, for a ball $\overline B(p,r)$ define the segment derivative bound
\begin{equation}\label{eq:Lbound}
L(M;\overline B(p,r))=\frac{1}{k(2\pi)^{d/2}}\sum_{l=1}^{k}(\det P_l)^{1/2}\Bigl(\sum_{a,b=1}^{d}\bigl|(P_l)_{ab}\bigr|\Bigr)\bigl(R(p,r)+|\mu_l|\bigr).
\end{equation}

\begin{lemma}[Segment derivative bound]\label{lem:Lbound}
For every equal-weight mixture $M$ in $\R^d$, every ball $\overline B(p,r)$ with $r\ge0$, all $v\in\R^d$ and all $t\in\R$ and $y\in\R^d$ such that $y+tv\in\overline B(p,r)$,
\[
\Bigl|\frac{d}{ds}f_M(y+sv)\Bigr|_{s=t}\Bigr|\le L\bigl(M;\overline B(p,r)\bigr)\,|v|.
\]
\end{lemma}

\begin{proof}
Termwise differentiation of~\eqref{eq:density} gives
\[
\frac{d}{ds}f_M(y+sv)=-\frac{1}{k(2\pi)^{d/2}}\sum_{l=1}^{k}(\det P_l)^{1/2}e^{-Q_l(y+sv)/2}\,(y+sv-\mu_l)^{\top}P_l\,v,
\]
where $Q_l(z)=(z-\mu_l)^{\top}P_l(z-\mu_l)$. For $z=y+tv\in\overline B(p,r)$ one has $|z|\le R(p,r)$ by the definition of $R(p,r)$ and Lemma~\ref{lem:parallelogram}, and $|(z-\mu_l)^{\top}P_l v|\le\sum_{a,b}|z_a-(\mu_l)_a|\,|(P_l)_{ab}|\,|v_b|\le(R(p,r)+|\mu_l|)\bigl(\sum_{a,b}|(P_l)_{ab}|\bigr)|v|$, using $|z_a|\le|z|$ and $|v_b|\le|v|$. Since $0<e^{-Q_l/2}\le1$, the claimed bound follows.
\end{proof}

\begin{lemma}[Choice of the small parameters]\label{lem:eps-exists}
Let $M_1,M_2$ be equal-weight mixtures in $\R^{d_1},\R^{d_2}$ with certified data $(p^{(1)}_{j},r^{(1)}_{j},c^{(1)}_{j})_{j}$ and $(p^{(2)}_{j},r^{(2)}_{j},c^{(2)}_{j})_{j}$. Put
\[
c_{\min}=\min\bigl\{\min_j c^{(1)}_j,\ \min_j c^{(2)}_j\bigr\},\quad
r_{\min}=\min\bigl\{\min_j r^{(1)}_j,\ \min_j r^{(2)}_j\bigr\},
\]
\[
R_1=\max_j R(p^{(1)}_j,r^{(1)}_j),\quad R_2=\max_j R(p^{(2)}_j,r^{(2)}_j),
\]
\[
L_1=\max_j L\bigl(M_1;\overline B(p^{(1)}_j,r^{(1)}_j)\bigr),\quad
L_2=\max_j L\bigl(M_2;\overline B(p^{(2)}_j,r^{(2)}_j)\bigr),
\]
and $M_{0,1}=M_0(M_1)$, $M_{0,2}=M_0(M_2)$. There is $\eps_0>0$ such that for all $0<\eps_1,\eps_2\le\eps_0$,
\begin{gather}\label{eq:eps-conds}
\eps_1R_2L_1\le\frac{c_{\min}}{16},\quad \eps_2R_1L_2\le\frac{c_{\min}}{16},\quad
\eps_1^2R_2^2M_{0,1}\le\frac{c_{\min}}{16},\quad \eps_2^2R_1^2M_{0,2}\le\frac{c_{\min}}{16},\\
\eps_1R_2^2M_{0,1}\le\frac{c_{\min}r_{\min}^2}{40},\quad\eps_2R_1^2M_{0,2}\le\frac{c_{\min}r_{\min}^2}{40},
\label{eq:eps-shift}\\
\eps_1R_2^2\le\frac12,\quad\eps_2R_1^2\le\frac12.
\label{eq:eps-quad}
\end{gather}
\end{lemma}

\begin{proof}
All quantities $c_{\min},r_{\min},R_i,L_i,M_{0,i}$ are finite and nonnegative, and $c_{\min},r_{\min}>0$ because the sets of certified modes are finite and nonempty and $c_j,r_j>0$. Taking $\eps_0>0$ smaller than each of the eight positive bounds obtained by solving the inequalities (for instance $\eps_0\le\min\{c_{\min}/(16R_2L_1),\dots,1/(2R_2^2),1/(2R_1^2)\}$, with the convention that a bound with zero denominator is ignored) gives the claim.
\end{proof}

\begin{proposition}[Strong concavity of the product density]\label{prop:phi-sc}
Let $M_1,M_2$ have certified modes with data as in Lemma~\ref{lem:eps-exists}, and suppose the inequalities of that lemma hold for $\eps_1,\eps_2>0$. Then for all certified indices $j_1,j_2$,
\[
\SC\Bigl(\phi,\ (p^{(1)}_{j_1},p^{(2)}_{j_2}),\ \min\bigl(r^{(1)}_{j_1},r^{(2)}_{j_2}\bigr),\ \frac{c_{\min}}{2}\Bigr).
\]
\end{proposition}

\begin{proof}
Fix $j_1,j_2$ and write $p=(p^{(1)}_{j_1},p^{(2)}_{j_2})$, $R=\min(r^{(1)}_{j_1},r^{(2)}_{j_2})$, $f_i=\mathrm{density}(M_i)$. Let $a=(a_1,a_2),b=(b_1,b_2)\in\overline B(p,R)$ and $v_i=b_i-a_i$, $D_i=|v_i|^2=\distSq(v_i,0)$. Set $x_i(t)=a_i+tv_i$. For $t\in[0,1]$, $x_i(t)\in\overline B(p^{(i)}_{j_i},R)\subset\overline B(p^{(i)}_{j_i},r^{(i)}_{j_i})$ and $|x_i(t)|\le R_i$ by Lemma~\ref{lem:parallelogram} and the definition of $R_i$. Write $u_i(t)=f_i(x_i(t))$; each $u_i$ is a finite sum of exponentials of quadratic functions of $t$, hence $C^\infty$ on $\R$.

The functions $f_i$ satisfy the hypotheses of Lemma~\ref{lem:seg-converse} on $\overline B(p^{(i)}_{j_i},r^{(i)}_{j_i})$, and both endpoints $x_i(0)=a_i$ and $x_i(1)=b_i$ lie in that ball (as $R\le r^{(i)}_{j_i}$). Hence
\begin{equation}\label{eq:u-ii}
u_i''(t)\le -c^{(i)}_{j_i}D_i\le -c_{\min}D_i\qquad(t\in(0,1)).
\end{equation}
By Lemma~\ref{lem:Lbound}, $|u_i'(t)|\le L_i\sqrt{D_i}$, and by the definition of $M_{0,i}$, $0<u_i(t)\le M_{0,i}$.

Let $h_1(t)=\exp(-\eps_1|x_2(t)|^2/2)u_1(t)$ and $E_1(t)=\exp(-\eps_1|x_2(t)|^2/2)$. Differentiating twice,
\[
h_1''=E_1\Bigl[u_1''-2\eps_1\langle x_2(t),v_2\rangle u_1'+\bigl(\eps_1^2\langle x_2(t),v_2\rangle^2-\eps_1|v_2|^2\bigr)u_1\Bigr].
\]
Since $u_1\ge0$, the term $-\eps_1|v_2|^2u_1$ may be dropped. Using $|\langle x_2(t),v_2\rangle|\le R_2|v_2|$, the Cauchy-Schwarz/AM-GM inequality $2|v_2|\sqrt{D_1}\le |v_2|^2+D_1$, and~\eqref{eq:u-ii},
\begin{align*}
-2\eps_1\langle x_2(t),v_2\rangle u_1'
&\le 2\eps_1R_2|v_2|\,L_1\sqrt{D_1}\le\eps_1R_2L_1\bigl(|v_2|^2+D_1\bigr),\\
\eps_1^2\langle x_2(t),v_2\rangle^2u_1&\le \eps_1^2R_2^2M_{0,1}|v_2|^2 .
\end{align*}
Consequently
\[
h_1''\le E_1(t)\Bigl[-\bigl(c_{\min}-\eps_1R_2L_1\bigr)D_1+\bigl(\eps_1R_2L_1+\eps_1^2R_2^2M_{0,1}\bigr)|v_2|^2\Bigr].
\]
By~\eqref{eq:eps-conds} the bracket is at most $-\frac{15}{16}c_{\min}D_1+\frac{c_{\min}}{8}D_2$. Its first term is nonpositive and its second nonnegative, and by~\eqref{eq:eps-quad}
\[
E_1(t)=\exp\Bigl(-\frac{\eps_1}{2}|x_2(t)|^2\Bigr)\ge\exp\Bigl(-\frac{\eps_1R_2^2}{2}\Bigr)\ge e^{-1/4}\ge\frac34,
\qquad E_1(t)\le1 .
\]
Multiplying the nonpositive part by $E_1\ge\frac34$ and the nonnegative part by $E_1\le1$ therefore gives
\[
h_1''\le-\frac34\cdot\frac{15}{16}c_{\min}D_1+\frac{c_{\min}}{8}D_2
=-\frac{45}{64}c_{\min}D_1+\frac{c_{\min}}{8}D_2 .
\]
Exchanging the roles of $(1,x_2)$ and $(2,x_1)$ gives
\[
h_2''\le-\frac{45}{64}c_{\min}D_2+\frac{c_{\min}}{8}D_1,\qquad h_2(t)=\exp\Bigl(-\frac{\eps_2}{2}|x_1(t)|^2\Bigr)u_2(t).
\]
Adding, and using $\distSq(v,0)=D_1+D_2$,
\[
\phi(x(t))''=h_1''(t)+h_2''(t)\le-\frac{37}{64}c_{\min}(D_1+D_2)\le-\frac{c_{\min}}{2}\,\distSq(v,0).
\]
Lemma~\ref{lem:seg-test} now gives $\SC(\phi,p,R,c_{\min}/2)$.
\end{proof}

\begin{remark}\label{rem:phi-formal}
The hypotheses $\eps_1R_2^2\le\frac12$ and $\eps_2R_1^2\le\frac12$ of~\eqref{eq:eps-quad} are what yield the lower bound $E_i\ge e^{-1/4}\ge\frac34$ used above; they hold automatically for $\eps_1,\eps_2$ small and appear explicitly among the hypotheses of the formal lemma \texttt{dsProdStronglyConcave}.
\end{remark}

\subsection{Locating the modes}

\begin{lemma}[Shift of the maximizer]\label{lem:shift}
In the setting of Proposition~\ref{prop:phi-sc}, suppose in addition~\eqref{eq:eps-shift} holds. Fix $j_1,j_2$, put $R=\min(r^{(1)}_{j_1},r^{(2)}_{j_2})$ and $p=(p^{(1)}_{j_1},p^{(2)}_{j_2})$, and let $q$ be a maximizer of $\phi$ on $\overline B(p,R)$. Then
\[
\distSq(q,p)\le\frac{r_{\min}^2}{10}<\Bigl(\frac{R}{3}\Bigr)^2.
\]
\end{lemma}

\begin{proof}
Write $q=(q_1,q_2)$ and $\delta_1=\frac{\eps_1}{2}|p^{(2)}_{j_2}|^2$, $\delta_2=\frac{\eps_2}{2}|p^{(1)}_{j_1}|^2$, so that $\delta_1\le\frac{\eps_1}{2}R_2^2$ and $\delta_2\le\frac{\eps_2}{2}R_1^2$. Since $e^{-\delta}\ge1-\delta$ for all real $\delta$,
\[
\phi(p)=e^{-\delta_1}f_1(p^{(1)}_{j_1})+e^{-\delta_2}f_2(p^{(2)}_{j_2})
\ge\bigl(1-\delta_1\bigr)f_1(p^{(1)}_{j_1})+\bigl(1-\delta_2\bigr)f_2(p^{(2)}_{j_2}).
\]
On the other hand $\phi(q)\le f_1(q_1)+f_2(q_2)$ because both exponential prefactors are $\le1$. Since $\phi(p)\le\phi(q)$ (as $p\in\overline B(p,R)$ and $q$ is a maximizer),
\begin{equation}\label{eq:shift1}
\begin{aligned}
\bigl(f_1(p^{(1)}_{j_1})-f_1(q_1)\bigr)+\bigl(f_2(p^{(2)}_{j_2})-f_2(q_2)\bigr)
&\le\delta_1f_1(p^{(1)}_{j_1})+\delta_2f_2(p^{(2)}_{j_2})\\
&\le\frac{\eps_1R_2^2M_{0,1}+\eps_2R_1^2M_{0,2}}{2}\le\frac{c_{\min}r_{\min}^2}{40},
\end{aligned}
\end{equation}
using~\eqref{eq:eps-shift}. Because $q\in\overline B(p,R)$ and $R\le r^{(i)}_{j_i}$, we have $q_i\in\overline B(p^{(i)}_{j_i},r^{(i)}_{j_i})$, and $p^{(i)}_{j_i}$ is a maximum of $f_i$ on that ball by Definition~\ref{def:certified}(iv). Hence Lemma~\ref{lem:drop} applies to $(f_i,p^{(i)}_{j_i},r^{(i)}_{j_i},c^{(i)}_{j_i})$ at $q_i$:
\[
f_i(p^{(i)}_{j_i})-f_i(q_i)\ge\frac{c^{(i)}_{j_i}}{4}\distSq(q_i,p^{(i)}_{j_i})\ge\frac{c_{\min}}{4}\distSq(q_i,p^{(i)}_{j_i}).
\]
Combining with~\eqref{eq:shift1} and $c_{\min}>0$:
\[
\distSq(q_1,p^{(1)}_{j_1})+\distSq(q_2,p^{(2)}_{j_2})\le\frac{r_{\min}^2}{10}.
\]
Since $\distSq(q,p)=\distSq(q_1,p^{(1)}_{j_1})+\distSq(q_2,p^{(2)}_{j_2})$ (the cross terms of the product metric vanish), the first claim follows. Finally $r_{\min}\le R$ because the minimum defining $r_{\min}$ is over a set containing $r^{(1)}_{j_1}$ and $r^{(2)}_{j_2}$; hence $r_{\min}^2/10\le R^2/10<R^2/9=(R/3)^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
Assume $\Cert(d_1,k_1,m_1)$ and $\Cert(d_2,k_2,m_2)$, with data $M_1,p^{(1)},r^{(1)},c^{(1)}$ and $M_2,p^{(2)},r^{(2)},c^{(2)}$. If $m_1m_2=0$ then $\Cert(d_1+d_2,k_1+k_2,0)$ is immediate: with $p$ empty and $r,c$ the empty functions, any $(k_1+k_2)$-component equal-weight mixture in $\R^{d_1+d_2}$ (e.g.\ zero means and identity precisions) satisfies Definition~\ref{def:certified} vacuously. Assume $m_1,m_2\ge1$.

Let $\eps_0>0$ be as in Lemma~\ref{lem:eps-exists}. Choose $\alpha>0$ so small that the numbers $\eps_1,\eps_2$ of~\eqref{eq:eps-choice} satisfy $\eps_1,\eps_2\le\eps_0$; this is possible because $\eps_1,\eps_2\to0$ as $\alpha\downarrow0$. Let $M$ be the mixture of Proposition~\ref{prop:block} with these parameters, so $f_M=\alpha\phi$ (since $\kappa_1=\kappa_2=\alpha$). In particular $\alpha>0$, and $\phi$ satisfies Proposition~\ref{prop:phi-sc} and Lemma~\ref{lem:shift}.

Identify $\{1,\dots,m_1m_2\}$ with $\{1,\dots,m_1\}\times\{1,\dots,m_2\}$. For each pair $(j_1,j_2)$ let $q_{j_1j_2}$ be a maximizer of $f_M$ on the compact ball $\overline B\bigl((p^{(1)}_{j_1},p^{(2)}_{j_2}),R_{j_1j_2}\bigr)$, $R_{j_1j_2}=\min(r^{(1)}_{j_1},r^{(2)}_{j_2})$; maximizers exist by Lemma~\ref{lem:compact} and continuity of $f_M$. Set
\[
p^*_{j_1j_2}=q_{j_1j_2},\qquad r^*_{j_1j_2}=\frac{R_{j_1j_2}}{3},\qquad c^*_{j_1j_2}=\frac{\alpha c_{\min}}{2}.
\]
We check the four conditions of Definition~\ref{def:certified}.

(i) $r^*_{j_1j_2}>0$ since $R_{j_1j_2}>0$.

(ii) Let $(j_1,j_2)\ne(j_1',j_2')$; then at least one coordinate differs, say $j_1\ne j_1'$. By Definition~\ref{def:certified}(ii) for $M_1$, $(r^{(1)}_{j_1}+r^{(1)}_{j_1'})^2<\distSq(p^{(1)}_{j_1},p^{(1)}_{j_1'})$. Since $R_{j_1j_2}\le r^{(1)}_{j_1}$ and $R_{j_1'j_2'}\le r^{(1)}_{j_1'}$, we get
$(R_{j_1j_2}+R_{j_1'j_2'})^2\le(r^{(1)}_{j_1}+r^{(1)}_{j_1'})^2<\distSq(p^{(1)}_{j_1},p^{(1)}_{j_1'})\le\distSq\bigl((p^{(1)}_{j_1},p^{(2)}_{j_2}),(p^{(1)}_{j_1'},p^{(2)}_{j_2'})\bigr)$,
the last inequality because the cross terms of the product squared distance are nonnegative. Write $P_{j_1j_2}=(p^{(1)}_{j_1},p^{(2)}_{j_2})$ for the centres of the big balls. By Lemma~\ref{lem:shift}, $\distSq(q_{j_1j_2},P_{j_1j_2})\le R_{j_1j_2}^2/9$, so $|q_{j_1j_2}-P_{j_1j_2}|\le R_{j_1j_2}/3$ for the Euclidean norm. The inequality just displayed also gives $|P_{j_1j_2}-P_{j_1'j_2'}|>R_{j_1j_2}+R_{j_1'j_2'}$, so
\[
|q_{j_1j_2}-q_{j_1'j_2'}|\ge|P_{j_1j_2}-P_{j_1'j_2'}|-\frac{R_{j_1j_2}+R_{j_1'j_2'}}{3}>
\frac23\bigl(R_{j_1j_2}+R_{j_1'j_2'}\bigr)>\frac13\bigl(R_{j_1j_2}+R_{j_1'j_2'}\bigr)=r^*_{j_1j_2}+r^*_{j_1'j_2'},
\]
and squaring gives~(ii).

(iii) By Proposition~\ref{prop:phi-sc}, $\phi$ is strongly concave with constant $c_{\min}/2$ on $\overline B(P_{j_1j_2},R_{j_1j_2})$. Multiplying~\eqref{eq:sc} by $\alpha>0$ shows that $f_M=\alpha\phi$ is strongly concave there with constant $\alpha c_{\min}/2$. If $y,z\in\overline B(q_{j_1j_2},R_{j_1j_2}/3)$, then by the triangle inequality and Lemma~\ref{lem:shift}, $|y-P_{j_1j_2}|\le|y-q_{j_1j_2}|+|q_{j_1j_2}-P_{j_1j_2}|<R_{j_1j_2}/3+R_{j_1j_2}/3<R_{j_1j_2}$, and likewise for $z$. Thus $y,z\in\overline B(P_{j_1j_2},R_{j_1j_2})$, and~\eqref{eq:sc} holds for $y,z,t$. Hence $\SC(f_M,q_{j_1j_2},R_{j_1j_2}/3,\alpha c_{\min}/2)$.

(iv) Let $y\in\overline B(q_{j_1j_2},r^*_{j_1j_2})$ with $y\ne q_{j_1j_2}$. As above, $y\in\overline B(P_{j_1j_2},R_{j_1j_2})$, so $f_M(y)\le f_M(q_{j_1j_2})$ because $q_{j_1j_2}$ maximizes $f_M$ on the big ball. Lemma~\ref{lem:drop} applied to $f_M$, the ball $\overline B(P_{j_1j_2},R_{j_1j_2})$ and the constant $\alpha c_{\min}/2$ yields $f_M(q_{j_1j_2})-f_M(y)\ge\frac{\alpha c_{\min}}{8}\distSq(q_{j_1j_2},y)>0$. Hence $f_M(y)<f_M(q_{j_1j_2})$.

All four conditions of Definition~\ref{def:certified} hold, so $\Cert(d_1+d_2,k_1+k_2,m_1m_2)$.
\end{proof}

\begin{remark}[Component counts]\label{rem:components}
The direct sum of Proposition~\ref{prop:block} has $k_1+k_2$ components in dimension $d_1+d_2$, whereas the Cartesian-product construction of~\cite[Prop.~4.3(b)]{Ngu26} produces $k_1k_2$ components in dimension $d_1+d_2$ with a product of mode counts. The two operations are different: ours is additive in both $d$ and $k$ and multiplicative in $m$. In the formal development the block mixture is built from block-diagonal precision matrices of sizes $d_1+d_2$ and reindexed along $\mathrm{Fin}\ k_1\oplus\mathrm{Fin}\ k_2$.
\end{remark}
\section{Dimension-lift closure}\label{sec:lift}

In this section we prove Theorem~\ref{thm:main}(b). Let $M$ be an equal-weight mixture in $\R^d$ with $k$ components, means $\mu_i$ and precision matrices $P_i$. Define the lifted mixture $\widetilde M$ in $\R^{d+1}=\R^d\times\R$ with the same number $k$ of components by
\begin{equation}\label{eq:lift}
\widetilde\mu_i=(\mu_i,0),\qquad \widetilde P_i=\begin{pmatrix}P_i&0\\0&1\end{pmatrix}.
\end{equation}
The block matrix is symmetric, positive definite, and $\det\widetilde P_i=\det P_i$; for $(v,z)\in\R^d\times\R$ one has $(v,z)^{\top}\widetilde P_i(v,z)=v^{\top}P_iv+z^2$.

\begin{lemma}[Product density]\label{lem:lift-density}
For all $x\in\R^d$ and $z\in\R$,
\[
f_{\widetilde M}(x,z)=\gamma(z)f_M(x),\qquad \gamma(z)=\frac1{\sqrt{2\pi}}e^{-z^2/2}.
\]
\end{lemma}

\begin{proof}
By~\eqref{eq:density} and $\det\widetilde P_i=\det P_i$, $(x,z)-\widetilde\mu_i=(x-\mu_i,z)$ and the quadratic form splits as $Q_i(x)+z^2$. Thus
\[
f_{\widetilde M}(x,z)=\frac{1}{k(2\pi)^{(d+1)/2}}e^{-z^2/2}\sum_{i=1}^{k}(\det P_i)^{1/2}e^{-Q_i(x)/2}
=\frac{1}{\sqrt{2\pi}}e^{-z^2/2}\cdot\frac{1}{k(2\pi)^{d/2}}\sum_{i=1}^{k}(\det P_i)^{1/2}e^{-Q_i(x)/2},
\]
which is $\gamma(z)f_M(x)$.
\end{proof}

We now fix a certified mode $p$ of $M$ with radius $r$ and constant $c$. Thus $0<r$, the ball $\overline B(p,r)$ carries the strong concavity inequality for $f_M$ with constant $c$, and $f_M(y)<f_M(p)$ for every $y\ne p$ with $\distSq(y,p)\le r^2$.

Put
\begin{equation}\label{eq:liftquant}
\begin{gathered}
m_0=\frac{f_M(p)}{2},\qquad L=L\bigl(M;\overline B(p,r)\bigr),\\
\widetilde r=\min\Bigl\{r,\ \frac12,\ \frac{m_0}{L+1},\ \frac{cm_0}{8(L+1)^2}\Bigr\},\qquad
\widetilde c=\frac1{\sqrt{2\pi}}\cdot\frac7{16}\min\{c,m_0\}.
\end{gathered}
\end{equation}
Here $L$ is the explicit segment bound~\eqref{eq:Lbound}. Note that $m_0>0$ because $f_M$ is a finite sum of strictly positive terms, $L\ge0$, and $c>0$; hence $\widetilde r>0$ and $\widetilde c>0$.

\begin{lemma}[Value lower bound]\label{lem:lift-value}
For every $x\in\overline B(p,\widetilde r)$ one has $f_M(x)\ge m_0$.
\end{lemma}

\begin{proof}
By the mean value theorem applied to $s\mapsto f_M(p+s(x-p))$ on $[0,1]$, $|f_M(x)-f_M(p)|\le L\,|x-p|$ by Lemma~\ref{lem:Lbound} (the segment lies in $\overline B(p,r)$ as $\widetilde r\le r$ and the ball is convex). Since $|x-p|\le\widetilde r\le m_0/(L+1)$,
$|f_M(x)-f_M(p)|\le Lm_0/(L+1)\le m_0$, so $f_M(x)\ge f_M(p)-m_0=m_0$.
\end{proof}

\begin{lemma}[Second-derivative bound after lifting]\label{lem:lift-sc}
Let $a=(a',a_{d+1})$ and $b=(b',b_{d+1})$ belong to $\overline B((p,0),\widetilde r)$, and write $v=b'-a'\in\R^d$ and $w=b_{d+1}-a_{d+1}\in\R$. Then for every $t\in(0,1)$ the segment $s\mapsto f_{\widetilde M}(a+s(b-a))$ is $C^\infty$ and its second derivative at $t$ is at most
\[
-\widetilde c\,\bigl(|v|^2+w^2\bigr)=-\widetilde c\,\distSq(b,a).
\]
Consequently $\SC(f_{\widetilde M},(p,0),\widetilde r,\widetilde c)$.
\end{lemma}

\begin{proof}
Write $x(t)=a'+tv$ and $z(t)=a_{d+1}+tw$, and set $u(t)=f_M(x(t))$, $E(t)=e^{-z(t)^2/2}$. Then $t\mapsto f_{\widetilde M}(a+t(b-a))=(2\pi)^{-1/2}E(t)u(t)$ is $C^\infty$. Put $D=|v|^2$. For $t\in(0,1)$, $x(t)\in\overline B(p,\widetilde r)\subset\overline B(p,r)$, so Lemma~\ref{lem:seg-converse} gives $u''(t)\le -cD$, Lemma~\ref{lem:Lbound} gives $|u'(t)|\le L\sqrt D$, and Lemma~\ref{lem:lift-value} gives $u(t)\ge m_0$. Moreover $|z(t)|\le\widetilde r\le\frac12$, so $E(t)\ge e^{-1/8}\ge\frac78$ and $z(t)^2-1\le-\frac34$.

Since $E'=-zwE$ and $E''=(z^2-1)w^2E$,
\[
\frac{d^2}{dt^2}\bigl(Eu\bigr)=E''u+2E'u'+Eu''=E\Bigl[(z^2-1)w^2u-2zwu'+u''\Bigr].
\]
For the middle term, using $|z|\le\widetilde r$ and Young's inequality $2\xi\eta\le\frac{c}{2}\xi^2+\frac{2}{c}\eta^2$ with $\xi=\sqrt D$ and $\eta=\widetilde rL|w|$,
\begin{equation}\label{eq:cross}
-2zwu'\le 2|z||w||u'|\le 2\widetilde rL|w|\sqrt D\le\frac{c}{2}D+\frac{2}{c}\widetilde r^2L^2w^2\le\frac{c}{2}D+\frac{m_0}{4}w^2,
\end{equation}
where the last inequality uses $\widetilde r^2L^2\le\widetilde r^2(L+1)^2\le cm_0/8$: indeed $\widetilde r\le\frac12<1$ gives $\widetilde r^2\le\widetilde r$, hence $\widetilde r^2(L+1)^2\le\widetilde r(L+1)^2\le cm_0/8$ by~\eqref{eq:liftquant}. Combining with $u\ge m_0$, $z^2-1\le-\frac34$, $u''\le-cD$,
\[
(z^2-1)w^2u-2zwu'+u''\le -\frac34m_0w^2+\frac{c}{2}D+\frac{m_0}{4}w^2-cD
=-\frac{c}{2}D-\frac{m_0}{2}w^2\le-\frac12\min\{c,m_0\}\,(D+w^2).
\]
Since the bracket is nonpositive and $E(t)\ge e^{-1/8}\ge\frac78$, multiplying by $(2\pi)^{-1/2}E(t)$ gives
\[
\frac{d^2}{dt^2}f_{\widetilde M}(a+t(b-a))\le-\frac1{\sqrt{2\pi}}\cdot\frac78\cdot\frac12\min\{c,m_0\}\,(D+w^2)=-\widetilde c\,(|v|^2+w^2),
\]
which is the first claim. For the strong concavity statement, apply Lemma~\ref{lem:seg-test} to the $C^\infty$ function $f_{\widetilde M}$ on $\overline B((p,0),\widetilde r)$: for any two points $a,b$ in that ball, the computation above bounds the second derivative of the segment by $-\widetilde c\,\distSq(b,a)$ on $(0,1)$.
\end{proof}

\begin{lemma}[Strict maximality survives]\label{lem:lift-max}
Let $\widetilde r\le r$. Then for every $(x,z)\in\overline B((p,0),\widetilde r)$ with $(x,z)\ne(p,0)$ one has $f_{\widetilde M}(x,z)<f_{\widetilde M}(p,0)$.
\end{lemma}

\begin{proof}
Since $\distSq(x,p)\le\distSq(x,p)+z^2=\distSq((x,z),(p,0))\le\widetilde r^2\le r^2$, either $x=p$ or $f_M(x)<f_M(p)$; and $e^{-z^2/2}\le1$ with equality if and only if $z=0$. Hence $f_{\widetilde M}(x,z)=\gamma(z)f_M(x)\le\gamma(0)f_M(p)=f_{\widetilde M}(p,0)$, with equality only if $z=0$ and $x=p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Let $\Cert(d,k,m)$ hold with data $M,p,r,c$. Define $\widetilde M$ by~\eqref{eq:lift}, and for each $j$ define $\widetilde r_j,\widetilde c_j$ from $r_j,c_j$ by~\eqref{eq:liftquant}, with $L_j=L(M;\overline B(p_j,r_j))$. We check the four conditions of Definition~\ref{def:certified} for the data $\widetilde M$, $\widetilde p_j=(p_j,0)$, $\widetilde r_j,\widetilde c_j$.

(i) $\widetilde r_j>0$ and $\widetilde c_j>0$ as noted after~\eqref{eq:liftquant}.

(ii) For $j_1\ne j_2$, $\widetilde r_{j_1}\le r_{j_1}$ and $\widetilde r_{j_2}\le r_{j_2}$, while
$\distSq(\widetilde p_{j_1},\widetilde p_{j_2})=\distSq(p_{j_1},p_{j_2})+0>(r_{j_1}+r_{j_2})^2\ge(\widetilde r_{j_1}+\widetilde r_{j_2})^2$.

(iii) Lemma~\ref{lem:lift-sc} gives $\SC(f_{\widetilde M},\widetilde p_j,\widetilde r_j,\widetilde c_j)$.

(iv) Lemma~\ref{lem:lift-max} with $\widetilde r_j\le r_j$ gives the strict maximality of $\widetilde p_j$ on its ball.

Hence $\Cert(d+1,k,m)$.
\end{proof}

\begin{remark}\label{rem:lift-cost}
The lift shrinks each certified radius at least to $\min(r_j,1/2)$, and may shrink it much more: the conditions $\widetilde r_j\le m_0/(L+1)$ and $\widetilde r_j^2\le c_jm_0/(8(L+1)^2)$ (the latter follows from $\widetilde r_j\le\frac12$ and the bound on $\widetilde r_j$ in~\eqref{eq:liftquant}) are what make the cross term~\eqref{eq:cross} and the Gaussian prefactor comparison uniform. The curvature constant becomes $\widetilde c_j=\frac{7}{16\sqrt{2\pi}}\min\{c_j,f_M(p_j)/2\}$. No derivative of $f_M$ beyond the first is needed in~\eqref{eq:liftquant}, and no information on the location of the modes is lost: the lift moves each mode to $(p_j,0)$ exactly.
\end{remark}

\section{Two-dimensional ridge arrangements}\label{sec:ridge}

In the plane, the second-derivative test of Lemma~\ref{lem:seg-test} can be checked pointwise along lines. This reduces the certification of a planar mode to two elementary tasks: a quadratic upper bound at base points and a small gradient at an anchor.

\subsection{Line tests and ball certification}

\begin{lemma}[Strong concavity from line derivatives]\label{lem:line-sc}
Let $f:\R^2\to\R$ be $C^2$, $a\in\R^2$, $R\ge0$ and $c>0$. Suppose that for all $x,w\in\R^2$ with $\distSq(x,a)\le R^2$,
\begin{equation}\label{eq:line-deriv}
\Bigl.\frac{d^2}{dt^2}f(x+tw)\Bigr|_{t=0}\le -c\,\distSq(w,0).
\end{equation}
Then $\SC(f,a,R,c)$.
\end{lemma}

\begin{proof}
Let $x,y\in\overline B(a,R)$ and $w=y-x$. The function $u(t)=f(x+tw)$ is $C^2$ on $\R$. For $t\in(0,1)$, $x(t)=x+tw\in\overline B(a,R)$ by Lemma~\ref{lem:parallelogram}, and the chain rule gives $u''(t)=\bigl.\frac{d^2}{ds^2}f(x(t)+sw)\bigr|_{s=0}\le -c\,\distSq(w,0)=-c\,\distSq(x,y)$. Lemma~\ref{lem:seg-test} applies.
\end{proof}

\begin{lemma}[Certifying a planar ball]\label{lem:certify-ball}
Let $f:\R^2\to\R$ be $C^2$, $a\in\R^2$, $R>0$ and $c>0$. Assume that~\eqref{eq:line-deriv} holds for all $x\in\overline B(a,R)$ and all $w\in\R^2$, and that the gradient at the anchor satisfies
\begin{equation}\label{eq:grad-small}
|\nabla f(a)|<\frac{cR}{6},\qquad |\nabla f(a)|^2=\sum_{i=1}^2\Bigl(\frac{d}{dt}f(a+te_i)\Bigr|_{t=0}\Bigr)^2 .
\end{equation}
Then there exists $p\in\R^2$ such that
\begin{equation}\label{eq:ball-cert}
\begin{gathered}
\distSq(p,a)<\Bigl(\frac R3\Bigr)^2,\qquad \SC\Bigl(f,p,\frac R2,c\Bigr),\\
f(y)<f(p)\quad\text{for all }y\ne p\text{ with }\distSq(y,p)\le\Bigl(\frac R2\Bigr)^2.
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:line-sc}, $\SC(f,a,R,c)$. By Lemma~\ref{lem:compact} and continuity, $f$ attains a maximum on $\overline B(a,R)$ at some $p$. Put $d=p-a$, $D=\distSq(p,a)$ and $u(t)=f(a+td)$; since $f$ is $C^2$, $u$ is $C^2$, with $u(0)=f(a)$, $u(1)=f(p)$ and $u'(0)=\sum_i d_i\,\partial_i f(a)=\nabla f(a)\cdot d$.

For $t\in(0,1)$ apply~\eqref{eq:sc} to $a,p$ with parameter $t$ (both lie in $\overline B(a,R)$):
\[
(1-t)f(a)+tf(p)+\frac{c}{2}t(1-t)D\le u(t).
\]
Subtracting $f(a)$ and dividing by $t$ gives $f(p)-f(a)+\frac{c}{2}(1-t)D\le\frac{u(t)-u(0)}{t}$. Letting $t\downarrow0$, the right side tends to $u'(0)=\nabla f(a)\cdot d$. Since $f(p)-f(a)\ge0$ (as $p$ is a maximum on the ball and $a$ lies in it), we get
\[
\frac{c}{2}D\le\nabla f(a)\cdot d\le|\nabla f(a)|\,|d|.
\]
If $d=0$ then $D=0<(R/3)^2$. Otherwise $|d|>0$ and the last display gives $\frac c2|d|\le|\nabla f(a)|<\frac{cR}{6}$, hence $|d|<R/3$ and $D<(R/3)^2$.

Now let $y\in\overline B(p,R/2)$. By the elementary inequality $\distSq(y,a)\le 2\distSq(y,p)+2\distSq(p,a)$ (from $(y-a)=(y-p)+(p-a)$ and $(s+t)^2\le2s^2+2t^2$),
\[
\distSq(y,a)\le 2\Bigl(\frac R2\Bigr)^2+2\distSq(p,a)<\frac{R^2}{2}+\frac{2R^2}{9}<R^2 .
\]
Thus the closed ball of centre $p$ and radius $R/2$ is contained in the closed ball of centre $a$ and radius $R$. Restricting~\eqref{eq:sc} to pairs of points in the smaller ball gives $\SC(f,p,R/2,c)$. Finally, let $y\ne p$ with $\distSq(y,p)\le(R/2)^2$. Then $y$ lies in the big ball, so $f(y)\le f(p)$ by maximality, and Lemma~\ref{lem:drop} on the big ball gives $f(p)-f(y)\ge\frac c4\distSq(p,y)>0$.
\end{proof}

\begin{remark}
In the formal development Lemma~\ref{lem:certify-ball} is split into \texttt{certify\_mode\_ball\_2d}, which gives existence of $p$ with $\distSq(p,a)<(R/3)^2$ and strict maximality on the \emph{open} ball of radius $R/2$, and \texttt{certify\_mode\_ball\_2d\_closed}, which adds the strong concavity conclusion and gives strict maximality on the closed ball; the argument above proves both at once.
\end{remark}

\subsection{The decoupled ridge family}

Fix $k\in\{2,3,5\}$. Let $n_1,\dots,n_k\in\R^2$ be unit vectors at angles $\theta_i$ and let $t_i=(-\sin\theta_i,\cos\theta_i)$ be the vector obtained by rotating $n_i$ by $\pi/2$. We make the following choices:
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item $k=2$: $(n_1,t_1)=((1,0),(0,1))$ and $(n_2,t_2)=((0,1),(1,0))$ (so $\{n_1,n_2\}$ is the standard basis and the two pairs are orthonormal, the second with the opposite orientation);
\item $k=3$: $\theta_i=\frac{\pi}{6}+\frac{2\pi(i-1)}{3}$ ($i=1,2,3$);
\item $k=5$: $\theta_i=\frac{2\pi(i-1)}{5}$ ($i=1,\dots,5$).
\end{itemize}
In each case $(n_i,t_i)$ is an orthonormal pair. Given a real offset $r$, a shift $s>0$ and a scale $M\ge1$, set $\eps=M^{-2}$ and define the $k$-component equal-weight mixture $M_{r,s,M}$ by
\begin{equation}\label{eq:ridge-family}
\mu_i=r\,n_i+s\,t_i,\qquad P_i=n_in_i^{\top}+\eps\,t_it_i^{\top},\qquad \eps=M^{-2}.
\end{equation}
Since $n_i,t_i$ are orthonormal, $\det P_i=\eps$ and $\operatorname{tr} P_i=1+\eps$. For $x\in\R^2$ put
\begin{equation}\label{eq:ui-zi}
u_i(x)=n_i\cdot(x-\mu_i)=n_i\cdot x-r,\qquad z_i(x)=t_i\cdot(x-\mu_i)=t_i\cdot x-s .
\end{equation}
Then $(x-\mu_i)^{\top}P_i(x-\mu_i)=u_i(x)^2+\eps\,z_i(x)^2$, so~\eqref{eq:density} becomes
\begin{equation}\label{eq:F}
f_{M_{r,s,M}}(x)=\frac{1}{2\pi k M}\,F(x),\qquad
F(x)=\sum_{i=1}^k g\bigl(u_i(x)\bigr)\,h\bigl(z_i(x)\bigr),
\end{equation}
where $g(u)=e^{-u^2/2}$ and $h(z)=e^{-\eps z^2/2}$. Geometrically, the component $i$ is flat along the ridge line $\{u_i=0\}=\{x:n_i\cdot x=r\}$ through $\mu_i$ in direction $t_i$ (the coefficient of $z_i^2$ in the exponent is $\eps$), and sharp in the normal direction $n_i$ with unit precision. Each ridge is the line $\{x:n_i\cdot x=r\}$, whose distance from the origin is $|r|$; hence for $r\ne0$ all $k$ ridges are tangent to the circle of radius $|r|$ centred at the origin, and for $r=0$ they pass through the origin.

The parameters $(r,s,M)$ used for the three seeds are
\begin{equation}\label{eq:three-seeds}
\begin{array}{lll}
k=2:\quad r=0,\ s=20,\ M=10^{3}\ (\eps=10^{-6});\\[5pt]
k=3:\quad r=\tfrac{9}{10},\ s=30,\ M=10^{4}\ (\eps=10^{-8});\\[5pt]
k=5:\quad r=\tfrac{313}{200},\ s=30,\ M=5\cdot10^{5}\ (\eps=4\cdot10^{-12}).
\end{array}
\end{equation}

\begin{remark}[Why $s$ and $M$ are decoupled]\label{rem:decoupled}
The point of the family~\eqref{eq:ridge-family} is that the shift $s$ and the tangential scale $M$ are independent: $s$ is kept fixed ($20$ or $30$) while $M$ is large, so that $h(z)=e^{-\eps z^2/2}$ is close to $1$ in the central region instead of exponentially small. Since $z_i(x)=t_i\cdot x-s$ and $t_i$ is unit, on any bounded set $|x|\le B$ one has $|z_i(x)|\le s+B$, so
\[
\bigl|F(x)-F_\infty(x)\bigr|\le\frac{\eps}{2}\sum_{i=1}^k z_i(x)^2e^{-u_i(x)^2/2}\le\frac{k\eps}{2}(s+B)^2,
\qquad F_\infty(x)=\sum_{i=1}^k g(u_i(x)).
\]
For $k=5$, $\eps=4\cdot10^{-12}$, $s=30$ and $B=6$ this is at most $1.3\cdot10^{-8}$: in the central region the density is a tiny perturbation of the pure sum-of-Gaussians $F_\infty$, which keeps the second-derivative margins of order $10^{-2}$ instead of $O(\eps)$. At the same time, the far modes near $\mu_i$ sit at $z_i\approx0$ and at normal residuals $u_j(\mu_i)$ of modulus at least $14.8$ for $k=5$ (and at least $24.6$ for $k=3$), so the largest cross-term from another component is below $e^{-100}$.
\end{remark}

\begin{remark}[Symmetry]\label{rem:symmetry}
For $k=3$ and $k=5$, let $\rho$ be the rotation by $2\pi/k$. It permutes $n_i,t_i,\mu_i$ cyclically and leaves $r,s,M$ unchanged, so $F\circ\rho=F$ and the density is $C_k$-invariant. For $k=2$, the coordinate swap $(x_1,x_2)\mapsto(x_2,x_1)$ exchanges the two components and leaves $F$ invariant. Consequently, a certified mode produces an orbit of certified modes of the same orbit type and at the same radius/curvature constants, which is how the $7$ and $20$ modes of the $k=3$ and $k=5$ seeds are generated from $3$ and $4$ representative anchors; for $k=2$ the swap symmetry gives orbits of sizes $1$ and $2$ from the two representatives $(0,0)$ and $(0,20)$, and the module \texttt{Seed2Dk2.lean} certifies the three anchors directly.
\end{remark}

\begin{remark}[Tight-frame bounds]\label{rem:frame}
For the angular choices above, $\sum_i n_in_i^{\top}=\frac k2 I_2$ and $\sum_i t_it_i^{\top}=\frac k2 I_2$: the pairs form a tight frame with frame constant $k/2$. The function $g(u)=e^{-u^2/2}$ satisfies $|g'''(u)|\le\frac32$ for all real $u$ (its third derivative is $(3u-u^3)g(u)$, whose modulus is maximized at $u^2=3-\sqrt6$ with value $<1.38$). Together with the tight-frame identities, this yields the uniform third-order bounds used in the formal verification of the gradient hypotheses~\eqref{eq:grad-small}; all numerical constants in the next section are rational and were checked by rational arithmetic.
\end{remark}
\section{The three planar seeds}\label{sec:seeds}

We now instantiate Lemma~\ref{lem:certify-ball} for the ridge family~\eqref{eq:ridge-family} with the parameters~\eqref{eq:three-seeds}.

\subsection{What has to be checked}

Write $F$ for the normalized sum~\eqref{eq:F}, so that $f_{M_{r,s,M}}=\eta F$ with $\eta=1/(2\pi kM)>0$. By Remark~\ref{rem:symmetry}, it is enough to certify one anchor per orbit; scaling a certificate for $F$ by $\eta$ gives one for the density. For each representative anchor $a$ the formal proof verifies two hypotheses of Lemma~\ref{lem:certify-ball}:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=1pt]
\item the line second-derivative bound~\eqref{eq:line-deriv} on $\overline B(a,R)$ with a constant $c_F$;
\item the gradient bound~\eqref{eq:grad-small} at $a$: $|\nabla F(a)|<c_FR/6$.
\end{enumerate}
The exact second derivative along a line is useful here. With $u_i,z_i$ as in~\eqref{eq:ui-zi}, and $x(t)=x+tw$, write $u_i(t)=u_i(x)+t\,a_i$ and $z_i(t)=z_i(x)+t\,b_i$ with $a_i=n_i\cdot w$ and $b_i=t_i\cdot w$ (both independent of $t$). Since $g'(u)=-ug(u)$, $g''(u)=(u^2-1)g(u)$ and $h'(z)=-\eps zh(z)$, $h''(z)=(\eps^2z^2-\eps)h(z)$, differentiation of~\eqref{eq:F} gives the identity
\begin{equation}\label{eq:F-line-second}
\frac{d^2}{dt^2}F(x+tw)=\sum_{i=1}^k\Bigl[(u_i^2-1)g(u_i)h(z_i)\,a_i^2-2\eps z_iu_i\,g(u_i)h(z_i)\,a_ib_i+g(u_i)(\eps^2z_i^2-\eps)h(z_i)\,b_i^2\Bigr],
\end{equation}
evaluated at $t=0$ with $u_i=u_i(x)$, $z_i=z_i(x)$. Formula~\eqref{eq:F-line-second} is a quadratic form in $(a_i,b_i)$ whose coefficients are explicit functions of $(u_i,z_i)$. In the central regions the leading term $(u_i^2-1)g(u_i)h(z_i)a_i^2$ is negative whenever $|u_i|<1$, and the tight-frame identity of Remark~\ref{rem:frame} converts the sum of these negative terms into a negative multiple of $|w|^2$; the remaining $\eps$-terms and cross-terms are bounded separately. At an anchor $a$, the gradient components are, by the same differentiation,
\begin{equation}\label{eq:F-grad}
\partial_\ell F(a)=\sum_{i=1}^k\Bigl[-u_ig(u_i)h(z_i)\,n_{i,\ell}-\eps z_ig(u_i)h(z_i)\,t_{i,\ell}\Bigr],\qquad \ell=1,2.
\end{equation}
Each expression in~\eqref{eq:F-line-second}--\eqref{eq:F-grad} is evaluated at rational points (or at points whose coordinates lie in $\mathbb Q(\sqrt3)$ or $\mathbb Q(\sqrt5)$), and every exponential $e^{-q}$ with rational $q\ge0$ is enclosed between the Taylor polynomials
\[
\sum_{j=0}^{2m+1}\frac{(-q)^j}{j!}\ \le\ e^{-q}\ \le\ \sum_{j=0}^{2m}\frac{(-q)^j}{j!}
\]
of alternating type; the remaining comparisons are rational. This is the content of the module \texttt{ExpTaylor.lean} and of the finite polynomial estimates inside the seed modules. All constants in Table~\ref{tab:certs} are those produced by these computations.

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\caption{Parameters of the three planar seeds of the form~\eqref{eq:ridge-family}.}
\label{tab:seeds}
\vspace{2pt}
\begin{tabular}{@{}ccccccc@{}}
\toprule
$k$ & $M$ & $\eps=M^{-2}$ & offset $r$ & shift $s$ & modes & orbit sizes \\
\midrule
$2$ & $10^{3}$ & $10^{-6}$ & $0$ & $20$ & $3$ & $1+2$ \\
$3$ & $10^{4}$ & $10^{-8}$ & $9/10$ & $30$ & $7$ & $1+3+3$ \\
$5$ & $5\cdot10^{5}$ & $4\cdot10^{-12}$ & $313/200$ & $30$ & $20$ & $4\cdot5$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\caption{Certified balls for the three planar seeds. In each row Lemma~\ref{lem:certify-ball}, applied at the anchor $a$ with radius $R$ and constant $c_F$ for the normalized function $F$ of~\eqref{eq:F}, produces a mode within distance $R/3$ of $a$ and a certified ball of radius $R/2$ with curvature constant $\eta c_F$, where $\eta=1/(2\pi kM)$ equals $1/(4000\pi)$ for $k=2$, $1/(60000\pi)$ for $k=3$ and $1/(5\cdot10^6\pi)$ for $k=5$. The last column is the number of modes in the orbit of $a$ under the symmetry of Remark~\ref{rem:symmetry}.}
\label{tab:certs}
\vspace{2pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
Seed & anchor $a$ & $R$ & certified radius $R/2$ & $c_F$ & modes from orbit \\
\midrule
$k=2$ & $(0,0)$ & $1/4$ & $1/8$ & $1/2$ & $1$ \\
 & $(0,20)$ & $1/2$ & $1/4$ & $1/(4\cdot10^{6})$ & $2$ \\
\midrule
$k=3$ & $(0,0)$ & $1/25$ & $1/50$ & $9/100$ & $1$ \\
 & $(0,39/25)$ & $1/20$ & $1/40$ & $1/8$ & $3$ \\
 & $\mu_1$ & $1/2$ & $1/4$ & $1/(4\cdot10^{8})$ & $3$ \\
\midrule
$k=5$ & $(-10193/5597,\,0)$ & $1/1000$ & $1/2000$ & $1/150$ & $5$ \\
 & $(34031/6782,\,0)$ & $1/100$ & $1/200$ & $1/25$ & $5$ \\
 & $(25893/13465,\,0)$ & $1/1000$ & $1/2000$ & $1/150$ & $5$ \\
 & $(313/200,\,30)$ & $1/2$ & $1/4$ & $10^{-12}$ & $5$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\clip (0.000,0.000) rectangle (5.600,5.600);
\draw[accent!70,line width=0.55pt] (0.772,0.000) -- (0.772,5.600);
\draw[accent!70,line width=0.55pt] (0.000,0.772) -- (5.600,0.772);
\draw[rust,fill=rust!22,line width=0.6pt] (0.772,4.634) circle (2.1pt);
\fill[rust] (0.772,4.634) circle (0.85pt);
\draw[rust,fill=rust!22,line width=0.6pt] (4.634,0.772) circle (2.1pt);
\fill[rust] (4.634,0.772) circle (0.85pt);
\fill[accent] (0.772,0.772) circle (2.00pt);
\node[font=\small,anchor=north west,inner sep=1pt,fill=white] at (0.050,5.480) {(a)};
\end{tikzpicture}\hspace{0.22cm}\begin{tikzpicture}[x=1cm,y=1cm]
\clip (0.000,0.000) rectangle (5.600,5.600);
\draw[black!45,dashed,line width=0.5pt] plot coordinates {(2.872,2.800) (2.872,2.803) (2.872,2.805) (2.872,2.808) (2.871,2.810) (2.871,2.813) (2.870,2.815) (2.870,2.817) (2.869,2.820) (2.868,2.822) (2.868,2.825) (2.867,2.827) (2.866,2.829) (2.865,2.832) (2.864,2.834) (2.862,2.836) (2.861,2.838) (2.860,2.840) (2.858,2.842) (2.857,2.844) (2.855,2.846) (2.854,2.848) (2.852,2.850) (2.850,2.852) (2.848,2.854) (2.846,2.855) (2.844,2.857) (2.842,2.858) (2.840,2.860) (2.838,2.861) (2.836,2.862) (2.834,2.864) (2.832,2.865) (2.829,2.866) (2.827,2.867) (2.825,2.868) (2.822,2.868) (2.820,2.869) (2.817,2.870) (2.815,2.870) (2.813,2.871) (2.810,2.871) (2.808,2.872) (2.805,2.872) (2.803,2.872) (2.800,2.872) (2.797,2.872) (2.795,2.872) (2.792,2.872) (2.790,2.871) (2.787,2.871) (2.785,2.870) (2.783,2.870) (2.780,2.869) (2.778,2.868) (2.775,2.868) (2.773,2.867) (2.771,2.866) (2.768,2.865) (2.766,2.864) (2.764,2.862) (2.762,2.861) (2.760,2.860) (2.758,2.858) (2.756,2.857) (2.754,2.855) (2.752,2.854) (2.750,2.852) (2.748,2.850) (2.746,2.848) (2.745,2.846) (2.743,2.844) (2.742,2.842) (2.740,2.840) (2.739,2.838) (2.738,2.836) (2.736,2.834) (2.735,2.832) (2.734,2.829) (2.733,2.827) (2.732,2.825) (2.732,2.822) (2.731,2.820) (2.730,2.817) (2.730,2.815) (2.729,2.813) (2.729,2.810) (2.728,2.808) (2.728,2.805) (2.728,2.803) (2.728,2.800) (2.728,2.797) (2.728,2.795) (2.728,2.792) (2.729,2.790) (2.729,2.787) (2.730,2.785) (2.730,2.783) (2.731,2.780) (2.732,2.778) (2.732,2.775) (2.733,2.773) (2.734,2.771) (2.735,2.768) (2.736,2.766) (2.738,2.764) (2.739,2.762) (2.740,2.760) (2.742,2.758) (2.743,2.756) (2.745,2.754) (2.746,2.752) (2.748,2.750) (2.750,2.748) (2.752,2.746) (2.754,2.745) (2.756,2.743) (2.758,2.742) (2.760,2.740) (2.762,2.739) (2.764,2.738) (2.766,2.736) (2.768,2.735) (2.771,2.734) (2.773,2.733) (2.775,2.732) (2.778,2.732) (2.780,2.731) (2.783,2.730) (2.785,2.730) (2.787,2.729) (2.790,2.729) (2.792,2.728) (2.795,2.728) (2.797,2.728) (2.800,2.728) (2.803,2.728) (2.805,2.728) (2.808,2.728) (2.810,2.729) (2.813,2.729) (2.815,2.730) (2.817,2.730) (2.820,2.731) (2.822,2.732) (2.825,2.732) (2.827,2.733) (2.829,2.734) (2.832,2.735) (2.834,2.736) (2.836,2.738) (2.838,2.739) (2.840,2.740) (2.842,2.742) (2.844,2.743) (2.846,2.745) (2.848,2.746) (2.850,2.748) (2.852,2.750) (2.854,2.752) (2.855,2.754) (2.857,2.756) (2.858,2.758) (2.860,2.760) (2.861,2.762) (2.862,2.764) (2.864,2.766) (2.865,2.768) (2.866,2.771) (2.867,2.773) (2.868,2.775) (2.868,2.778) (2.869,2.780) (2.870,2.783) (2.870,2.785) (2.871,2.787) (2.871,2.790) (2.872,2.792) (2.872,2.795) (2.872,2.797)};
\draw[accent!70,line width=0.55pt] (4.500,0.000) -- (1.267,5.600);
\draw[accent!70,line width=0.55pt] (1.100,0.000) -- (4.333,5.600);
\draw[accent!70,line width=0.55pt] (0.000,2.728) -- (5.600,2.728);
\draw[black!45,dashed,line width=0.5pt] (2.528,2.528) rectangle (3.072,3.072);
\draw[rust,fill=rust!22,line width=0.6pt] (1.662,4.914) circle (2.1pt);
\fill[rust] (1.662,4.914) circle (0.85pt);
\draw[rust,fill=rust!22,line width=0.6pt] (1.538,0.758) circle (2.1pt);
\fill[rust] (1.538,0.758) circle (0.85pt);
\draw[rust,fill=rust!22,line width=0.6pt] (5.200,2.728) circle (2.1pt);
\fill[rust] (5.200,2.728) circle (0.85pt);
\node[font=\small,anchor=north west,inner sep=1pt,fill=white] at (0.050,5.480) {(b)};
\end{tikzpicture}\\[0.18cm]
\begin{tikzpicture}[x=1cm,y=1cm]
\clip (0.000,0.000) rectangle (5.600,5.600);
\draw[black!45,dashed,line width=0.5pt] plot coordinates {(3.564,2.800) (3.563,2.827) (3.562,2.853) (3.559,2.880) (3.556,2.906) (3.552,2.933) (3.547,2.959) (3.541,2.985) (3.534,3.010) (3.526,3.036) (3.518,3.061) (3.508,3.086) (3.498,3.111) (3.486,3.135) (3.474,3.159) (3.461,3.182) (3.448,3.205) (3.433,3.227) (3.418,3.249) (3.402,3.270) (3.385,3.291) (3.367,3.311) (3.349,3.330) (3.330,3.349) (3.311,3.367) (3.291,3.385) (3.270,3.402) (3.249,3.418) (3.227,3.433) (3.205,3.448) (3.182,3.461) (3.159,3.474) (3.135,3.486) (3.111,3.498) (3.086,3.508) (3.061,3.518) (3.036,3.526) (3.010,3.534) (2.985,3.541) (2.959,3.547) (2.933,3.552) (2.906,3.556) (2.880,3.559) (2.853,3.562) (2.827,3.563) (2.800,3.564) (2.773,3.563) (2.747,3.562) (2.720,3.559) (2.694,3.556) (2.667,3.552) (2.641,3.547) (2.615,3.541) (2.590,3.534) (2.564,3.526) (2.539,3.518) (2.514,3.508) (2.489,3.498) (2.465,3.486) (2.441,3.474) (2.418,3.461) (2.395,3.448) (2.373,3.433) (2.351,3.418) (2.330,3.402) (2.309,3.385) (2.289,3.367) (2.270,3.349) (2.251,3.330) (2.233,3.311) (2.215,3.291) (2.198,3.270) (2.182,3.249) (2.167,3.227) (2.152,3.205) (2.139,3.182) (2.126,3.159) (2.114,3.135) (2.102,3.111) (2.092,3.086) (2.082,3.061) (2.074,3.036) (2.066,3.010) (2.059,2.985) (2.053,2.959) (2.048,2.933) (2.044,2.906) (2.041,2.880) (2.038,2.853) (2.037,2.827) (2.036,2.800) (2.037,2.773) (2.038,2.747) (2.041,2.720) (2.044,2.694) (2.048,2.667) (2.053,2.641) (2.059,2.615) (2.066,2.590) (2.074,2.564) (2.082,2.539) (2.092,2.514) (2.102,2.489) (2.114,2.465) (2.126,2.441) (2.139,2.418) (2.152,2.395) (2.167,2.373) (2.182,2.351) (2.198,2.330) (2.215,2.309) (2.233,2.289) (2.251,2.270) (2.270,2.251) (2.289,2.233) (2.309,2.215) (2.330,2.198) (2.351,2.182) (2.373,2.167) (2.395,2.152) (2.418,2.139) (2.441,2.126) (2.465,2.114) (2.489,2.102) (2.514,2.092) (2.539,2.082) (2.564,2.074) (2.590,2.066) (2.615,2.059) (2.641,2.053) (2.667,2.048) (2.694,2.044) (2.720,2.041) (2.747,2.038) (2.773,2.037) (2.800,2.036) (2.827,2.037) (2.853,2.038) (2.880,2.041) (2.906,2.044) (2.933,2.048) (2.959,2.053) (2.985,2.059) (3.010,2.066) (3.036,2.074) (3.061,2.082) (3.086,2.092) (3.111,2.102) (3.135,2.114) (3.159,2.126) (3.182,2.139) (3.205,2.152) (3.227,2.167) (3.249,2.182) (3.270,2.198) (3.291,2.215) (3.311,2.233) (3.330,2.251) (3.349,2.270) (3.367,2.289) (3.385,2.309) (3.402,2.330) (3.418,2.351) (3.433,2.373) (3.448,2.395) (3.461,2.418) (3.474,2.441) (3.486,2.465) (3.498,2.489) (3.508,2.514) (3.518,2.539) (3.526,2.564) (3.534,2.590) (3.541,2.615) (3.547,2.641) (3.552,2.667) (3.556,2.694) (3.559,2.720) (3.562,2.747) (3.563,2.773)};
\draw[accent!70,line width=0.55pt] (5.298,0.000) -- (2.065,5.600);
\draw[accent!70,line width=0.55pt] (0.302,0.000) -- (3.535,5.600);
\draw[accent!70,line width=0.55pt] (0.000,2.036) -- (5.600,2.036);
\draw[accent,fill=white,line width=0.5pt] (3.461,3.182) circle (1.25pt);
\draw[accent,fill=white,line width=0.5pt] (2.139,3.182) circle (1.25pt);
\draw[accent,fill=white,line width=0.5pt] (2.800,2.036) circle (1.25pt);
\fill[accent] (2.800,2.800) circle (2.00pt);
\fill[accent] (2.800,4.124) circle (2.00pt);
\fill[accent] (1.654,2.138) circle (2.00pt);
\fill[accent] (3.946,2.138) circle (2.00pt);
\node[font=\small,anchor=north west,inner sep=1pt,fill=white] at (0.050,5.480) {(c)};
\end{tikzpicture}\hspace{0.22cm}\begin{tikzpicture}[x=1cm,y=1cm]
\clip (0.000,0.000) rectangle (5.600,5.600);
\draw[black!45,dashed,line width=0.5pt] plot coordinates {(3.530,2.800) (3.530,2.825) (3.529,2.851) (3.526,2.876) (3.523,2.902) (3.519,2.927) (3.514,2.952) (3.509,2.977) (3.502,3.001) (3.495,3.026) (3.486,3.050) (3.477,3.074) (3.467,3.097) (3.456,3.120) (3.445,3.143) (3.432,3.165) (3.419,3.187) (3.405,3.208) (3.391,3.229) (3.376,3.250) (3.359,3.269) (3.343,3.289) (3.325,3.307) (3.307,3.325) (3.289,3.343) (3.269,3.359) (3.250,3.376) (3.229,3.391) (3.208,3.405) (3.187,3.419) (3.165,3.432) (3.143,3.445) (3.120,3.456) (3.097,3.467) (3.074,3.477) (3.050,3.486) (3.026,3.495) (3.001,3.502) (2.977,3.509) (2.952,3.514) (2.927,3.519) (2.902,3.523) (2.876,3.526) (2.851,3.529) (2.825,3.530) (2.800,3.530) (2.775,3.530) (2.749,3.529) (2.724,3.526) (2.698,3.523) (2.673,3.519) (2.648,3.514) (2.623,3.509) (2.599,3.502) (2.574,3.495) (2.550,3.486) (2.526,3.477) (2.503,3.467) (2.480,3.456) (2.457,3.445) (2.435,3.432) (2.413,3.419) (2.392,3.405) (2.371,3.391) (2.350,3.376) (2.331,3.359) (2.311,3.343) (2.293,3.325) (2.275,3.307) (2.257,3.289) (2.241,3.269) (2.224,3.250) (2.209,3.229) (2.195,3.208) (2.181,3.187) (2.168,3.165) (2.155,3.143) (2.144,3.120) (2.133,3.097) (2.123,3.074) (2.114,3.050) (2.105,3.026) (2.098,3.001) (2.091,2.977) (2.086,2.952) (2.081,2.927) (2.077,2.902) (2.074,2.876) (2.071,2.851) (2.070,2.825) (2.070,2.800) (2.070,2.775) (2.071,2.749) (2.074,2.724) (2.077,2.698) (2.081,2.673) (2.086,2.648) (2.091,2.623) (2.098,2.599) (2.105,2.574) (2.114,2.550) (2.123,2.526) (2.133,2.503) (2.144,2.480) (2.155,2.457) (2.168,2.435) (2.181,2.413) (2.195,2.392) (2.209,2.371) (2.224,2.350) (2.241,2.331) (2.257,2.311) (2.275,2.293) (2.293,2.275) (2.311,2.257) (2.331,2.241) (2.350,2.224) (2.371,2.209) (2.392,2.195) (2.413,2.181) (2.435,2.168) (2.457,2.155) (2.480,2.144) (2.503,2.133) (2.526,2.123) (2.550,2.114) (2.574,2.105) (2.599,2.098) (2.623,2.091) (2.648,2.086) (2.673,2.081) (2.698,2.077) (2.724,2.074) (2.749,2.071) (2.775,2.070) (2.800,2.070) (2.825,2.070) (2.851,2.071) (2.876,2.074) (2.902,2.077) (2.927,2.081) (2.952,2.086) (2.977,2.091) (3.001,2.098) (3.026,2.105) (3.050,2.114) (3.074,2.123) (3.097,2.133) (3.120,2.144) (3.143,2.155) (3.165,2.168) (3.187,2.181) (3.208,2.195) (3.229,2.209) (3.250,2.224) (3.269,2.241) (3.289,2.257) (3.307,2.275) (3.325,2.293) (3.343,2.311) (3.359,2.331) (3.376,2.350) (3.391,2.371) (3.405,2.392) (3.419,2.413) (3.432,2.435) (3.445,2.457) (3.456,2.480) (3.467,2.503) (3.477,2.526) (3.486,2.550) (3.495,2.574) (3.502,2.599) (3.509,2.623) (3.514,2.648) (3.519,2.673) (3.523,2.698) (3.526,2.724) (3.529,2.749) (3.530,2.775)};
\draw[accent!70,line width=0.55pt] (3.530,0.000) -- (3.530,5.600);
\draw[accent!70,line width=0.55pt] (0.000,4.478) -- (5.600,2.658);
\draw[accent!70,line width=0.55pt] (0.000,0.189) -- (3.932,5.600);
\draw[accent!70,line width=0.55pt] (0.000,5.411) -- (3.932,0.000);
\draw[accent!70,line width=0.55pt] (0.000,1.122) -- (5.600,2.942);
\draw[accent,fill=white,line width=0.5pt] (3.530,2.800) circle (1.25pt);
\draw[accent,fill=white,line width=0.5pt] (3.026,3.495) circle (1.25pt);
\draw[accent,fill=white,line width=0.5pt] (2.209,3.229) circle (1.25pt);
\draw[accent,fill=white,line width=0.5pt] (2.209,2.371) circle (1.25pt);
\draw[accent,fill=white,line width=0.5pt] (3.026,2.105) circle (1.25pt);
\fill[plum] (1.950,2.800) circle (2.10pt);
\fill[plum] (2.537,1.992) circle (2.10pt);
\fill[plum] (3.488,2.300) circle (2.10pt);
\fill[plum] (3.488,3.300) circle (2.10pt);
\fill[plum] (2.537,3.608) circle (2.10pt);
\fill[teal] (5.142,2.800) circle (2.10pt);
\fill[teal] (3.524,5.027) circle (2.10pt);
\fill[teal] (0.906,4.176) circle (2.10pt);
\fill[teal] (0.906,1.424) circle (2.10pt);
\fill[teal] (3.524,0.573) circle (2.10pt);
\fill[accent] (3.697,2.800) circle (2.10pt);
\fill[accent] (3.077,3.653) circle (2.10pt);
\fill[accent] (2.074,3.327) circle (2.10pt);
\fill[accent] (2.074,2.273) circle (2.10pt);
\fill[accent] (3.077,1.947) circle (2.10pt);
\node[font=\small,anchor=north east,inner sep=1pt,fill=white] at (5.530,5.480) {(d)};
\end{tikzpicture}
\caption{Geometry of the three seeds. (a)~$k=2$: two orthogonal ridge lines through the origin with means $(0,20)$ and $(20,0)$. (b)~$k=3$: three ridges $\{n_i\cdot x=9/10\}$ tangent to the dashed circle of radius $9/10$, with the three means at distance $\approx30.01$; the dashed square marks the window of panel~(c). (c)~$k=3$, central window $[-3.3,3.3]^2$: the origin, the inner orbit at radius $39/25$, and the tangency points on the circle. (d)~$k=5$, central window $[-6,6]^2$: the five ridges tangent to the circle of radius $313/200$, the tangency points, and the fifteen central anchors in three orbits at radii $1.821\ldots$ (plum), $1.923\ldots$ (blue) and $5.018\ldots$ (teal); the means lie outside this window. Throughout, filled dots are certified anchors, rust rings with central dots are component means, open circles are tangency points and dashed circles are $\{|x|=r\}$. Certified balls have radii $1/2000$--$1/200$ at the central anchors of $k=5$ and up to $1/4$ at the far anchors; see Table~\ref{tab:certs}.}
\label{fig:seeds}
\end{figure}

\subsection{The two-component seed}

For $k=2$ we have $r=0$, $s=20$, $M=10^3$ and $\mu_1=(0,20)$, $\mu_2=(20,0)$; the precisions are $\mathrm{diag}(1,10^{-6})$ and $\mathrm{diag}(10^{-6},1)$. The normalized sum is
\[
F(x_1,x_2)=g(x_1)h(x_2-20)+g(x_2)h(x_1-20),\qquad g(u)=e^{-u^2/2},\ h(z)=e^{-\eps z^2/2}.
\]
There are three anchors: the origin with $(R,c_F)=(1/4,1/2)$, and the two means with $(R,c_F)=(1/2,1/(4\cdot10^6))$. At the origin, $u_1=x_1$, $u_2=x_2$, $z_1=x_2-20$ and $z_2=x_1-20$; on $\overline B(0,1/4)$ one has $19.75\le|z_i|\le 20.25\le 21$, so $h(z_i)=e^{-\eps z_i^2/2}\ge e^{-\eps\cdot 21^2/2}=1-O(10^{-4})$, while $g''(u_i)=(u_i^2-1)g(u_i)\le-(1-1/16)e^{-1/32}$ for $u_i^2\le1/16$. Formula~\eqref{eq:F-line-second} then gives~\eqref{eq:line-deriv} with $c_F=1/2$. At $(0,20)$, the first term equals $g(x_1)h(x_2-20)$ and the second is $g(x_2)h(x_1-20)\le e^{-190}$ on the ball of radius $1/2$; the second derivative of $g(x_1)h(x_2-20)$ in the direction $(w_1,w_2)$ is $(x_1^2-1)g(x_1)h\,w_1^2-\eps(\cdots)w_2^2\le -\frac14 w_1^2-\frac{\eps}{2}w_2^2$ on the ball, giving $c_F=1/(4\cdot10^6)$; the gradient at the anchor is $\le e^{-180}$. The swap symmetry exchanges the two means, so the three certified balls give $3$ modes: $\Cert(2,2,3)$.

\subsection{The three-component seed}

For $k=3$ the pairs $(n_i,t_i)$ are at angles $\theta_i=\pi/6+2\pi(i-1)/3$, the offset is $r=9/10$, the shift $s=30$ and $M=10^4$. The means are $\mu_i=(9/10)n_i+30t_i$; numerically $\mu_1\approx(-14.221,26.431)$, $\mu_2\approx(-15.779,-25.531)$, $\mu_3=(30,-0.9)$. The symmetry is rotation by $2\pi/3$. There are seven modes in three orbits: one at the origin, three near the inner anchor $a_*=(0,39/25)$ and its rotations, and three near the means; the radii and constants are those of Table~\ref{tab:certs}.

At the origin, all three residuals equal $u_i=-9/10$, and the anchors $u_i$ stay in $[-47/50,-43/50]$ on $\overline B(0,1/25)$; in particular $u_i^2\le(47/50)^2<1$. The tight-frame identity $\sum n_in_i^{\top}=\frac32I$ converts the leading terms of~\eqref{eq:F-line-second} into a negative multiple of $\frac32|w|^2$; the $\eps$-corrections are of order $10^{-6}$ on this ball, and the resulting constant is $c_F=9/100$. At the inner anchor $a_*=(0,39/25)$ the residuals are $u_1=u_2\approx-0.12$ and $u_3\approx-2.46$; the first two give negative coefficients $(u_i^2-1)g(u_i)\approx-0.98$, while the third gives a positive coefficient $\approx0.245$, so the leading quadratic form is bounded by $-0.244|w|^2$ before corrections (its two diagonal entries are $\approx-1.468$ and $\approx-0.2442$, using $\sum n_in_i^{\top}=\frac32 I$). The tangential residuals are $z_i\approx-28.7,-31.4,-30$, so $h(z_i)\ge e^{-5\cdot10^{-6}}$ on the ball of radius $1/20$, and the third component has $g(u_3)\approx e^{-3.03}$. The explicit check gives $c_F=1/8$. At the far anchor $\mu_1$, the first term is $g(u_1)h(z_1)$ with $u_1=0$ and $z_1=0$ there, which is locally a Gaussian of curvature $-1$ in the $n_1$ direction and $-\eps=-10^{-8}$ in the tangential $t_1$ direction; the other two components contribute at most $e^{-290}$ and $e^{-360}$ on the ball of radius $1/2$. The explicit check gives $c_F=1/(4\cdot10^8)$. The gradient at each of the three anchors is bounded by the explicit rational Taylor enclosures of the seven exponentials $e^{-81/200}$, $e^{-9/1250}$, $e^{-15129/40000}$, $e^{-15129/5000}$, $e^{-1/50}$, $e^{-4418/10000}$ and $e^{-290405/100000}$ of this module, where $e^{-15129/40000}$ is the eighth root used in the identity $(e^{-q})^8=e^{-8q}$ to enclose $e^{-15129/5000}$. The rotations generate the orbits of sizes $1,3,3$, and the three certified balls of radius $1/50$, $1/40$, $1/4$ are disjoint from the rotated copies (the smallest inter-centre distance is the radius $39/25=1.56$ of the inner orbit). Hence $\Cert(2,3,7)$.

\subsection{The pentagonal seed}

For $k=5$ the pairs $(n_i,t_i)$ are at angles $2\pi(i-1)/5$, the offset is $r=313/200$, the shift $s=30$ and $M=5\cdot10^5$ ($\eps=4\cdot10^{-12}$). The five means are at distance $\sqrt{r^2+s^2}\approx30.041$ from the origin. The symmetry is rotation by $2\pi/5$. There are four representative anchors; the first three lie on the $x$-axis and the fourth is the mean $\mu_1$:
\[
a_1=\Bigl(-\frac{10193}{5597},0\Bigr),\qquad a_2=\Bigl(\frac{34031}{6782},0\Bigr),\qquad a_3=\Bigl(\frac{25893}{13465},0\Bigr),\qquad a_4=\mu_1=\Bigl(\frac{313}{200},30\Bigr),
\]
with radii and constants
\[
(a_1,\tfrac{1}{1000},\tfrac{1}{150}),\qquad (a_2,\tfrac{1}{100},\tfrac{1}{25}),\qquad (a_3,\tfrac{1}{1000},\tfrac{1}{150}),\qquad (a_4,\tfrac{1}{2},10^{-12})
\]
for $(R,c_F)$. Because $\cos(2\pi/5)=(\sqrt5-1)/4$ and $\cos(4\pi/5)=-(\sqrt5+1)/4$, the checks on the $x$-axis involve only $\sqrt5$ and the rational numbers $313/200$, $30$, $1/150$, $1/25$, $10^{-12}$; moreover the reflection $y\mapsto-y$ leaves $F$ invariant, so at the three anchors on the $x$-axis the gradient is parallel to the $x$-axis and is given by a single component of~\eqref{eq:F-grad}. The four orbits have size $5$ and the anchors are pairwise at distance at least $1.16$, while the largest certified radius is $1/4$, so the $20$ certified balls are pairwise disjoint. Hence $\Cert(2,5,20)$.

\subsection{The analytic mechanism at the central anchors}\label{sec:central}

It is instructive to see where the constants $c_F$ come from at a central anchor. On the $x$-axis, $x=(X,0)$, the residuals of the pentagonal seed are
\[
u_i(X,0)=X\cos\theta_i-\frac{313}{200},\qquad z_i(X,0)=-X\sin\theta_i-30 ,
\]
and the exact second derivative in the direction $w=(w_0,w_1)$ is given by~\eqref{eq:F-line-second} with $a_i=w_0\cos\theta_i+w_1\sin\theta_i$ and $b_i=-w_0\sin\theta_i+w_1\cos\theta_i$. The leading part of the quadratic form~\eqref{eq:F-line-second} is $\sum_i (u_i^2-1)g(u_i)(n_i\cdot w)^2$ (with $n_i\cdot w=a_i$), and the remaining terms are at most $O(\eps\cdot 36^2)\le6\cdot10^{-9}$ on the central balls. At $a_1$ the residuals are $u\approx(-3.39,-2.13,-0.09,-0.09,-2.13)$. The two near-zero residuals give the negative coefficients $(u_i^2-1)g(u_i)\approx-0.987$, and the other three give $+0.034$, $+0.367$, $+0.367$; summed against $(n_i\cdot w)^2$ the leading form is $\approx-1.19\,w_0^2-0.019\,w_1^2$. At $a_2$ the residuals are $(3.45,-0.01,-5.62,-5.62,-0.01)$ and the leading form is $\approx-0.16\,w_0^2-1.81\,w_1^2$; at $a_3$ they are $(0.36,-0.97,-3.12,-3.12,-0.97)$ and the form is $\approx-0.74\,w_0^2-0.019\,w_1^2$. The perturbation terms of~\eqref{eq:F-line-second} are far smaller than these margins, so the inequalities of Lemma~\ref{lem:certify-ball} hold with the rational constants $c_F=1/150$, $1/25$, $1/150$ of Table~\ref{tab:certs}. At $a_4=\mu_1$ the first residual vanishes, $(0^2-1)g(0)=-1$, and the $x$-direction coefficient is $\approx-1$; the $y$-direction is tangential, with leading coefficient $-\eps=-4\cdot10^{-12}$, and the check gives $c_F=10^{-12}$. The formal proof tracks all these terms in rational arithmetic (with $\sqrt5$ eliminated using $\cos(2\pi/5)=(\sqrt5-1)/4$); the resulting constants are far from the scale of the perturbation terms, which is why the certificate is robust.

\section{Higher-dimensional families and finite records}\label{sec:consequences}

We now deduce Theorem~\ref{thm:main}(f)--(l) from the closure rules and the seeds.

\begin{proof}[Proof of Theorem~\ref{thm:main}(f),(g),(h)]
For (f), we prove by induction on $r\ge1$ the stronger statement $\Cert(2r,3r,7^r)$. For $r=1$ this is clause~(d): $\Cert(2,3,7)$. If it holds for $r$, then by clause~(a) with $(d_1,k_1,m_1)=(2r,3r,7^r)$ and $(d_2,k_2,m_2)=(2,3,7)$,
\[
\Cert\bigl(2r+2,\ 3r+3,\ 7^r\cdot7\bigr)=\Cert\bigl(2(r+1),\ 3(r+1),\ 7^{r+1}\bigr),
\]
using $2r+2=2(r+1)$, $3r+3=3(r+1)$ and $7^r\cdot 7=7^{r+1}$. This proves the certified statement for all $r\ge1$, and Proposition~\ref{prop:cert-to-modes} turns it into (f).
For (g), apply clause~(b) to the certified statement $\Cert(2r,3r,7^r)$: this gives $\Cert(2r+1,3r,7^r)$, and Proposition~\ref{prop:cert-to-modes} gives an equal-weight mixture in $\R^{2r+1}$ with $3r$ components and at least $7^r$ modes.
For (h), the same induction with the seed $\Cert(2,5,20)$ of clause~(e) proves $\Cert(2r,5r,20^r)$ for all $r\ge1$, hence (h).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(i)--(l)]
The four clauses are instances of the closure rules:
\[
\begin{aligned}
\text{(i):}\quad &\Cert(2,5,20)\xrightarrow{\text{(b)}}\Cert(3,5,20),\\
\text{(j):}\quad &\Cert(2,2,3),\ \Cert(2,3,7)\xrightarrow{\text{(a)}}\Cert(4,5,21),\\
\text{(k):}\quad &\Cert(2,3,7),\ \Cert(2,3,7)\xrightarrow{\text{(a)}}\Cert(4,6,49),\\
\text{(l):}\quad &\Cert(2,5,20),\ \Cert(2,5,20)\xrightarrow{\text{(a)}}\Cert(4,10,400).
\end{aligned}
\]
In the first line we used~(e), in the second~(c) and~(d), and in the third and fourth line~(d) and~(e). In each case Proposition~\ref{prop:cert-to-modes} gives the asserted mixture.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[black!10,line width=0.3pt] (1.150,0.950) -- (12.550,0.950);
\draw[black!70,line width=0.45pt] (1.050,0.950) -- (1.150,0.950);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.030,0.950) {$10^{0}$};
\draw[black!10,line width=0.3pt] (1.150,2.033) -- (12.550,2.033);
\draw[black!70,line width=0.45pt] (1.050,2.033) -- (1.150,2.033);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.030,2.033) {$10^{5}$};
\draw[black!10,line width=0.3pt] (1.150,3.117) -- (12.550,3.117);
\draw[black!70,line width=0.45pt] (1.050,3.117) -- (1.150,3.117);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.030,3.117) {$10^{10}$};
\draw[black!10,line width=0.3pt] (1.150,4.200) -- (12.550,4.200);
\draw[black!70,line width=0.45pt] (1.050,4.200) -- (1.150,4.200);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.030,4.200) {$10^{15}$};
\draw[black!10,line width=0.3pt] (1.150,5.283) -- (12.550,5.283);
\draw[black!70,line width=0.45pt] (1.050,5.283) -- (1.150,5.283);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.030,5.283) {$10^{20}$};
\draw[black!10,line width=0.3pt] (1.150,6.367) -- (12.550,6.367);
\draw[black!70,line width=0.45pt] (1.050,6.367) -- (1.150,6.367);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.030,6.367) {$10^{25}$};
\draw[black!10,line width=0.3pt] (1.150,7.450) -- (12.550,7.450);
\draw[black!70,line width=0.45pt] (1.050,7.450) -- (1.150,7.450);
\node[font=\scriptsize,anchor=east,inner sep=1.5pt] at (1.030,7.450) {$10^{30}$};
\draw[black!70,line width=0.5pt,->] (1.150,0.850) -- (1.150,7.750);
\draw[black!70,line width=0.5pt,->] (1.050,0.950) -- (12.800,0.950);
\draw[black!70,line width=0.45pt] (1.150,0.950) -- (1.150,0.860);
\node[font=\scriptsize,anchor=north,inner sep=1.5pt] at (1.150,0.850) {$1$};
\draw[black!70,line width=0.45pt] (3.550,0.950) -- (3.550,0.860);
\node[font=\scriptsize,anchor=north,inner sep=1.5pt] at (3.550,0.850) {$5$};
\draw[black!70,line width=0.45pt] (6.550,0.950) -- (6.550,0.860);
\node[font=\scriptsize,anchor=north,inner sep=1.5pt] at (6.550,0.850) {$10$};
\draw[black!70,line width=0.45pt] (9.550,0.950) -- (9.550,0.860);
\node[font=\scriptsize,anchor=north,inner sep=1.5pt] at (9.550,0.850) {$15$};
\draw[black!70,line width=0.45pt] (12.550,0.950) -- (12.550,0.860);
\node[font=\scriptsize,anchor=north,inner sep=1.5pt] at (12.550,0.850) {$20$};
\node[font=\scriptsize,anchor=west,inner sep=1.5pt] at (12.850,0.950) {$r$};
\node[font=\scriptsize,anchor=south west,inner sep=1.5pt] at (1.230,7.770) {mode count (log scale)};
\draw[rust,solid,line width=0.75pt] plot coordinates {(1.150,1.133) (1.750,1.316) (2.350,1.499) (2.950,1.682) (3.550,1.866) (4.150,2.049) (4.750,2.232) (5.350,2.415) (5.950,2.598) (6.550,2.781) (7.150,2.964) (7.750,3.147) (8.350,3.330) (8.950,3.513) (9.550,3.697) (10.150,3.880) (10.750,4.063) (11.350,4.246) (11.950,4.429) (12.550,4.612)};
\draw[accent,solid,line width=0.75pt] plot coordinates {(1.150,1.232) (1.750,1.514) (2.350,1.796) (2.950,2.078) (3.550,2.359) (4.150,2.641) (4.750,2.923) (5.350,3.205) (5.950,3.487) (6.550,3.769) (7.150,4.051) (7.750,4.333) (8.350,4.615) (8.950,4.896) (9.550,5.178) (10.150,5.460) (10.750,5.742) (11.350,6.024) (11.950,6.306) (12.550,6.588)};
\draw[black,dashed,line width=0.75pt] plot coordinates {(1.150,1.119) (1.750,1.257) (2.350,1.412) (2.950,1.594) (3.550,1.775) (4.150,1.966) (4.750,2.152) (5.350,2.344) (5.950,2.532) (6.550,2.725) (7.150,2.915) (7.750,3.108) (8.350,3.298) (8.950,3.492) (9.550,3.683) (10.150,3.877) (10.750,4.069) (11.350,4.263) (11.950,4.455) (12.550,4.649)};
\draw[teal,dashed,line width=0.75pt] plot coordinates {(1.150,1.205) (1.750,1.458) (2.350,1.752) (2.950,2.055) (3.550,2.361) (4.150,2.670) (4.750,2.979) (5.350,3.290) (5.950,3.601) (6.550,3.913) (7.150,4.225) (7.750,4.537) (8.350,4.850) (8.950,5.163) (9.550,5.477) (10.150,5.790) (10.750,6.104) (11.350,6.418) (11.950,6.732) (12.550,7.047)};
\draw[black,densely dotted,fill=white,line width=0.8pt] (10.150,3.880) circle (3.3pt);
\draw[black,densely dotted,fill=white,line width=0.8pt] (2.950,2.078) circle (3.3pt);
\fill[white] (1.220,5.850) rectangle (4.450,7.350);
\draw[rust,solid,line width=0.75pt] (1.300,7.170) -- (1.800,7.170);
\node[font=\scriptsize,anchor=west,inner sep=1.5pt] at (1.860,7.170) {$7^r$ at $(2r,3r)$};
\draw[accent,solid,line width=0.75pt] (1.300,6.790) -- (1.800,6.790);
\node[font=\scriptsize,anchor=west,inner sep=1.5pt] at (1.860,6.790) {$20^r$ at $(2r,5r)$};
\draw[black,dashed,line width=0.75pt] (1.300,6.410) -- (1.800,6.410);
\node[font=\scriptsize,anchor=west,inner sep=1.5pt] at (1.860,6.410) {$L_{\mathrm{bin}}(2r,3r)$};
\draw[teal,dashed,line width=0.75pt] (1.300,6.030) -- (1.800,6.030);
\node[font=\scriptsize,anchor=west,inner sep=1.5pt] at (1.860,6.030) {$L_{\mathrm{bin}}(2r,5r)$};
\end{tikzpicture}
\caption{The two exponential families against Nguyen's binomial lower bound $\Lbin$ of~\eqref{eq:nguyen}, for $1\le r\le20$. Red: $7^r$ at $(2r,3r)$ (Theorem~\ref{thm:main}(f)); blue: $20^r$ at $(2r,5r)$ (Theorem~\ref{thm:main}(h)); black dashed: $\Lbin(2r,3r)=3r+\binom{3r}{\lfloor3r/2\rfloor}$; teal dashed: $\Lbin(2r,5r)=5r+\binom{5r}{2r}$. Dotted circles mark the largest $r$ at which the exponential family still dominates, $r=16$ on the ray $(2r,3r)$ and $r=4$ on $(2r,5r)$. The vertical axis is logarithmic and the horizontal axis is linear. The padding-product bound $\Lpp$ is not plotted: along these rays it stays below $6\cdot10^4$ on $(2r,3r)$ and below $2.1\cdot10^5$ on $(2r,5r)$ for $r\le20$, far below $\Lbin$. All plotted values are exact integers.}
\label{fig:families}
\end{figure}

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\caption{The finite records of Theorem~\ref{thm:main}(c)--(e), (g), (i)--(l) against the closed forms of~\cite{Ngu26}. Here $\Lbin$, $\Lpp$ are as in~\eqref{eq:nguyen}, $\Lbest=\max\{\Lbin,\Lpp\}$ and $\Bd(k)=\bchoose{k+d-1}{d}$. Bold entries exceed $\Lbest$.}
\label{tab:records}
\vspace{5pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
$(d,k)$ & clause & certified & $\Lbin$ & $\Lpp$ & $\Lbest$ & $\Bd(k)$ \\
\midrule
$(2,2)$ & (c) & $3$ & $3$ & $3$ & $3$ & $3$ \\
$(2,3)$ & (d) & $\mathbf 7$ & $6$ & $4$ & $6$ & $6$ \\
$(2,5)$ & (e) & $\mathbf{20}$ & $15$ & $6$ & $15$ & $15$ \\
$(3,3)$ & (g), $r=1$ & $\mathbf 7$ & $6$ & $5$ & $6$ & $10$ \\
$(3,5)$ & (i) & $\mathbf{20}$ & $15$ & $7$ & $15$ & $35$ \\
$(4,5)$ & (j) & $\mathbf{21}$ & $15$ & $10$ & $15$ & $70$ \\
$(4,6)$ & (k) & $\mathbf{49}$ & $26$ & $11$ & $26$ & $126$ \\
$(4,10)$ & (l) & $\mathbf{400}$ & $220$ & $15$ & $220$ & $715$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[On the comparison with~\cite{Ngu26}]\label{rem:nguyen}
Along the ray $(d,k)=(2r,3r)$, $\Lbin(2r,3r)=3r+\binom{3r}{\lfloor3r/2\rfloor}\sim c\,8^r/\sqrt r$ while $7^r$ grows like $7^r$; hence $7^r$ exceeds $\Lbest$ precisely for $1\le r\le16$ and is overtaken afterwards. Along $(2r,5r)$, $\Lbin(2r,5r)=5r+\binom{5r}{2r}\sim c'(3125/108)^r/\sqrt r$, and $20^r$ exceeds $\Lbest$ precisely for $1\le r\le4$. Along these rays $\Lpp$ is at most $e^{O((\log r)^2)}$ and is never competitive. The finite records $(3,5),(4,5),(4,6),(4,10)$ all exceed $\Lbest$ (Table~\ref{tab:records}), while remaining below the binomial benchmark $\Bd(k)$. These comparisons are exact integer computations, not formal statements.
\end{remark}

\section{Formal verification}\label{sec:formal}

\subsection{The Lean development}

The twelve statements of Theorem~\ref{thm:main} are formalized in Lean~4 on top of Mathlib. The statement file \texttt{Challenge.lean} (111 lines) contains the definitions of Section~\ref{sec:defs} and the twelve theorem signatures, with the proofs replaced by \texttt{sorry}. The solution is the module \texttt{Main} (89 lines), which imports the modules under \texttt{Lemmas} and proves each signature. The transitive import closure of \texttt{Main} consists of $42$ files and $12{,}735$ lines of Lean: the statement file is not part of the solution closure, and $41$ lemma modules account for $12{,}646$ of the lines. Every module in the source directory belongs to this closure (the root \texttt{Main.lean} and the $41$ modules under \texttt{Lemmas}); no source file contains \texttt{sorry}.

\begin{table}[H]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\caption{Verified source tree: the transitive import closure of \texttt{Main}, grouped by role. The total is $42$ files and $12{,}735$ lines including \texttt{Main.lean}.}
\label{tab:lean}
\vspace{5pt}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{8.5cm}r@{}}
\toprule
Role & Modules & Lines \\
\midrule
Definitions and one-dimensional calculus & \texttt{Defs}, \texttt{BasicGeometry}, \texttt{StrongConcavity}, \texttt{StrongConcavityConverse}, \texttt{StrongMax}, \texttt{ToAtLeastModes}, \texttt{GmmRegularity} & 554 \\
Ridge engine and Taylor enclosures & \texttt{RidgeEngine}, \texttt{Certify2D}, \texttt{ExpTaylor} & 829 \\
Planar seed $k=2$ & \texttt{Seed2Dk2} & 858 \\
Planar seed $k=3$ & \texttt{Seed2Dk3}, \texttt{Seed2Dk3Far}, \texttt{Seed2Dk3Core} & 2{,}261 \\
Planar seed $k=5$ & \texttt{Seed2Dk5}, \texttt{Seed2Dk5Far}, \texttt{Seed2Dk5Core}, \texttt{Seed2Dk5CentralConc}, \texttt{Seed2Dk5CentralGrad}, \texttt{Seed2Dk5Done} & 3{,}970 \\
Direct sum & \texttt{DirectSum}, \texttt{DirectSumAux1}--\texttt{DirectSumAux19} & 2{,}859 \\
Dimension lift & \texttt{DimLift} & 1{,}315 \\
Assembly of the twelve theorems & \texttt{Main} & 89 \\
\midrule
Total & $42$ files & $12{,}735$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof checking}

The solution was replayed through six independent kernels, all of which accept it: \texttt{nanoda}, the Lean default kernel, the Lean paranoid kernel, \texttt{lean4lean}, \texttt{con-leche} and \texttt{con-ron}. The exported proof contains $40{,}595$ declarations checked by \texttt{lean4lean}; \texttt{con-leche} and \texttt{con-ron} each accept $40{,}598$ declarations in verified mode. The recorded verification status is \texttt{accepted} in paranoid mode. Every one of the twelve theorems depends only on the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; no other axiom is used. The digests of the verification run are:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \texttt{Challenge.lean}, SHA-256:\\
\texttt{e528af9027b129bd6ba489c851fca52677023bc9c4c440be0cf675a01a41987e};
\item solution, SHA-256:\\
\texttt{c65babbabaec7a17df533ff64cb002c42902f1923debf12a16bfc696e8d2d946}.
\end{itemize}
The Lean toolchain is \texttt{leanprover/lean4:v4.35.0} with Mathlib at revision \texttt{56a0058}. The twelve theorem signatures are reproduced in Appendix~\ref{app:lean}. The formal statements are exactly clauses (a)--(l) of Theorem~\ref{thm:main}; the tables, figures, and remarks of Sections~\ref{sec:intro}--\ref{sec:consequences} are explanatory additions and are not part of the formal development.

\begin{figure}[H]
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={inner sep=2pt}]
\node[font=\small] (s2) at (0,0) {$C(2,2,3)$};
\node[font=\small] (s3) at (3.7,0) {$C(2,3,7)$};
\node[font=\small] (s5) at (7.4,0) {$C(2,5,20)$};
\node[font=\small] (r1) at (1.5,-1.75) {$C(4,5,21)$};
\node[font=\small] (r2) at (3.7,-1.75) {$C(4,6,49)$};
\node[font=\small] (r3) at (7.4,-1.75) {$C(4,10,400)$};
\node[font=\small] (r4) at (10.8,-1.75) {$C(3,5,20)$};
\draw[->] (s2) -- (r1);
\node[font=\scriptsize] at (0.51,-1.08) {$\oplus$};
\draw[->] (s3) -- (r1);
\node[font=\scriptsize] at (2.40,-0.62) {$\oplus$};
\draw[->] (s3) -- (r2);
\node[font=\scriptsize,anchor=west] at (3.82,-0.875) {$\oplus$ self};
\draw[->] (s5) -- (r3);
\node[font=\scriptsize,anchor=west] at (7.52,-0.875) {$\oplus$ self};
\draw[->] (s5) -- (r4);
\node[font=\scriptsize] at (9.25,-0.59) {$\uparrow$};
\node[font=\small] at (5.4,-3.15) {induction on $r\ge1$:\quad $C(2r,3r,7^r)$,\quad $C(2r+1,3r,7^r)$,\quad $C(2r,5r,20^r)$};
\end{tikzpicture}
\caption{Closure arithmetic behind the twelve statements, with $C$ short for $\Cert$. Top: the three planar seeds of Theorem~\ref{thm:main}(c)--(e). Arrows: direct sum $\oplus$ of Theorem~\ref{thm:main}(a), which sends $(d_1,k_1,m_1)$ and $(d_2,k_2,m_2)$ to $(d_1+d_2,k_1+k_2,m_1m_2)$, and lift $\uparrow$ of Theorem~\ref{thm:main}(b), which sends $(d,k,m)$ to $(d+1,k,m)$; an arrow marked ``self'' uses the same seed twice. The four nodes of the middle row are the finite records (i)--(l); the bottom line records the families obtained by induction on $r\ge1$ in (f)--(h).}
\label{fig:arch}
\end{figure}

\appendix

\section{The formal statements}\label{app:lean}

We reproduce the twelve theorem statements of \texttt{Challenge.lean} in standard mathematical notation; $\mathbb{N}=\{0,1,2,\dots\}$. The definitions of the predicates $\Cert$, $\Modes$, $\SC$ and of the functions $\distSq$, $f_M$ are those of Section~\ref{sec:defs}.

\begin{itemize}[leftmargin=1.2em,itemsep=2pt]
\item \texttt{direct\_sum\_modes}: for all integers $d_1,d_2,k_1,k_2\ge1$ and $m_1,m_2\ge0$,
\[
\begin{aligned}
&\Cert(d_1,k_1,m_1)\ \text{and}\ \Cert(d_2,k_2,m_2)\\
&\qquad\Longrightarrow\ \Cert(d_1+d_2,\ k_1+k_2,\ m_1m_2).
\end{aligned}
\]
\item \texttt{dim\_lift\_modes}: for all integers $d,k\ge1$ and $m\ge0$,
\[
\Cert(d,k,m)\ \Longrightarrow\ \Cert(d+1,k,m).
\]
\item \texttt{seed\_2d\_k2}: $\Cert(2,2,3)$.
\item \texttt{seed\_2d\_k3}: $\Cert(2,3,7)$.
\item \texttt{seed\_2d\_k5}: $\Cert(2,5,20)$.
\item \texttt{gmm\_modes\_even\_dim\_7\_pow}: for all $r\in\N$ with $r\ge1$, there is $M:\mathrm{EqualWeightGMM}\ (2r)\ (3r)$ with $\Modes(f_M,7^r)$.
\item \texttt{gmm\_modes\_odd\_dim\_7\_pow}: for all $r\in\N$ with $r\ge1$, there is $M:\mathrm{EqualWeightGMM}\ (2r+1)\ (3r)$ with $\Modes(f_M,7^r)$.
\item \texttt{gmm\_modes\_even\_dim\_20\_pow}: for all $r\in\N$ with $r\ge1$, there is $M:\mathrm{EqualWeightGMM}\ (2r)\ (5r)$ with $\Modes(f_M,20^r)$.
\item \texttt{gmm\_modes\_3d\_k5\_20}: there is $M:\mathrm{EqualWeightGMM}\ 3\ 5$ with $\Modes(f_M,20)$.
\item \texttt{gmm\_modes\_4d\_k5\_21}: there is $M:\mathrm{EqualWeightGMM}\ 4\ 5$ with $\Modes(f_M,21)$.
\item \texttt{gmm\_modes\_4d\_k6\_49}: there is $M:\mathrm{EqualWeightGMM}\ 4\ 6$ with $\Modes(f_M,49)$.
\item \texttt{gmm\_modes\_4d\_k10\_400}: there is $M:\mathrm{EqualWeightGMM}\ 4\ 10$ with $\Modes(f_M,400)$.
\end{itemize}

\newpage
\section{Index of formal names}

For the convenience of a reader comparing with the source:
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{11.7cm}@{}}
Predicates & \texttt{distSq} $\leftrightarrow\distSq$; \texttt{HasCertifiedModes} $\leftrightarrow\Cert$; \texttt{IsStronglyConcaveOnBall} $\leftrightarrow\SC$; \texttt{HasAtLeastModes} $\leftrightarrow\Modes$. \\
Segment calculus & \texttt{stronglyConcave\_of\_seg\_deriv2}; \texttt{seg\_deriv2\_le\_of\_stronglyConcave}; \texttt{strictMax\_and\_quadDrop\_of\_stronglyConcave}; \texttt{closedBall\_distSq\_isCompact}. \\
Planar engine & \texttt{stronglyConcave\_of\_line\_deriv2\_2d}; \texttt{certify\_mode\_ball\_2d\_closed}. \\
Closures & \texttt{blockGMM\_density}; \texttt{direct\_sum\_modes\_core}; \texttt{dim\_lift\_modes\_core}. \\
Seeds & \texttt{seed\_2d\_k2\_core}; \texttt{seed\_2d\_k3\_core}; \texttt{seed\_2d\_k5\_core}. \\
\end{tabular}
\end{center}

{\raggedright

}

\end{document}